\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.37in,textheight=9in,headsep=17pt,centering]{geometry}
\usepackage{booktabs,enumitem,array,tabularx,microtype,tikz,needspace}
\DeclareMicrotypeSet[expansion]{manuscript}{encoding={T1,TS1},family={rm*,sf*}}
\UseMicrotypeSet[expansion]{manuscript}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{18364F}
\definecolor{sea}{HTML}{00655F}
\definecolor{steel}{HTML}{405A6C}
\definecolor{brick}{HTML}{9D431B}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\color{ink}\@title\par\end{center}}
\renewcommand{\@captionfont}{\normalfont\small}
\renewcommand{\@captionheadfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.12\baselineskip plus 4pt minus 2pt}{.62\baselineskip}%
  {\normalfont\large\scshape\centering\color{ink}}}
\makeatother
\usepackage[colorlinks,linkcolor=ink,urlcolor=sea,citecolor=sea,bookmarksnumbered,
  pdfdisplaydoctitle,pdftitle={Moving Perimeters at the Extreme Circles of Rooted SLE},
  pdfauthor={Da Wu},pdfsubject={Relative densities near the endpoints of the classical perimeter interval},
  pdfkeywords={Liouville quantum gravity, quantum disk, large deviations, conformal welding, SLE}]{hyperref}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheoremstyle{result}{9pt plus 2pt minus 2pt}{7pt plus 2pt minus 2pt}
  {\itshape}{}{\color{ink}\bfseries}{.}{.48em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\kap}{\kappa}

\newcommand{\cH}{\mathcal H}

\newcommand{\crad}{\operatorname{crad}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em #1}}
\newcommand{\contentsrow}[2]{\ref{#1}&\hyperref[#1]{#2}&\pageref{#1}\\}

\newcommand{\one}{\mathbf 1}

\newcommand{\var}{\operatorname{Var}}

\newcommand{\nroot}{\mathfrak n}

\newcommand{\HH}{\mathbb H}

\newcommand{\ee}{\mathbf e}
\newcommand{\nn}{\mathbf n}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\CP}{\cite{C}}

\newcommand{\aff}{\mathsf A}
\newcommand{\res}{\mathsf R}

\newcommand{\geom}{\mathfrak F}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\Ecal}{\mathcal E}

\newcommand{\lik}{\mathsf w}
\newcommand{\bbeta}{\bar\beta}

\newcommand{\vphi}{\varphi}

\title[Moving Perimeters of Rooted SLE]{Moving Perimeters at the Extreme Circles\\ of Rooted SLE}
\author{Da Wu}
\date{30 December 2026}
\begin{document}
\begin{abstract}
We study the density and circle selection law when a prescribed
perimeter approaches an endpoint of the classical range by many
noise scales. We work in the rooted heavy-sphere experiment of
\emph{Critical Perimeters of Rooted SLE on a Liouville Sphere}
and use its local estimates. From inside, a radial integral over
contact heights gives relative asymptotics for arbitrary rates of
approach. It interpolates between different numbers of effective
constraints. From outside, a quadratic minimization gives the
decay rate. Gaussian prefactors hold in a growing power window.
Farther out we give a relative reduction to positive integrals of
growing dimension. For tied rates in that range a fixed-dimensional
formula remains open.
\end{abstract}
\maketitle
\begin{center}\small
\begin{tabular*}{.94\linewidth}{@{}r@{\hspace{1.1em}}l@{\extracolsep{\fill}}r@{}}
\toprule
\multicolumn{2}{@{}l}{\textsc{Contents}}&\textsc{Page}\\ \midrule
\contentsrow{intro}{The Question and the Results}
\contentsrow{geometry}{Contact Heights and Their Radial Derivative}
\contentsrow{power}{Probability Bounds on a Moving Scale}
\contentsrow{charts}{A Distant Mark and Local Coordinates}
\contentsrow{match}{Length After Fitting the Contact Heights}
\contentsrow{kernel}{The Sphere Density on a Moving Scale}
\contentsrow{inside}{Approach from the Interior}
\contentsrow{outside}{Approach from the Exterior}
\contentsrow{finite}{A Relative Reduction Beyond the Power Window}
\contentsrow{tests}{Transitions and Failure Tests}
&\hyperref[refs]{References}&\pageref{refs}\\
\bottomrule
\end{tabular*}\end{center}

\section{The Question and the Results}\label{intro}
At the largest classical perimeter a line through four equally
strong poles can be much less likely than a line through two.
What happens if the target moves inwards by many noise scales?
There is a second scale. A pole of order $a$ allows a normal
displacement of size $t^{1/(1-a)}$ at a length deficit $t$.
That displacement can still be much smaller than the noise
$\gamma$, even if $t/\gamma$ tends to infinity. For four orders
$a=1/2$ the transition occurs at $t\asymp\sqrt\gamma$.
Moving outwards poses a different problem. One has to estimate
a small density on the far side of the classical maximum.

\subsection{Experiment and Dependence on the Companion}
We use the conventions of \CP, dated 29 December 2026. This
addendum takes the indicated results and estimates of that
manuscript as inputs. Its main new estimates concern uniformity
in moving heights, moments and conditioning costs. We detail
these upgrades below. The numbering prefixed by C refers to
that edition. In particular C, Theorem 5 concerns bounded
$(r-l)/\gamma$. Pointwise convergence there does not imply any
of the relative estimates below.

Put $\kap=\gamma^2\downarrow0$ and use Zhan's oriented loop
measure rooted at $\infty$ \cite[Theorem 4.1]{zhan}. Restrict
to $A$ on the left and $B$ on the right, $A\ne B$ finite, then
normalize. Independently use the heavy sphere of C, (1.1), with
distinct marked points $p_i$, orders $0<\chi_i<2$,
$\delta=\sum\chi_i-4>0$ and $\Lambda>0$. Write $a_i=\chi_i/2$,
and use $a_\infty=0$ for an unmarked root. We specify the
probability computation explicitly in Section~\ref{kernel}.
The common perimeter $\ell_\gamma$ uses semicircle averages in
a disk coordinate. Denote its density in \emph{ordinary length}
by $p_\gamma$ and use the continuous disintegration C, (8.7).

Let $\rho$ be the classical planar length density of C, (1.2)--(1.3).
Thus $\rho=h\sqrt{g}$ with $g(w)=4/(1+|w|^2)^2$, $h=e^{Y_*/2}$.
The oriented lines $L$ with $A$ weakly on the left and $B$ weakly
on the right are the weak separators. Let $F(L)$ be the integral
of $\rho$ along $L$. Its range is $[l_-,l_+]$. For either endpoint
$l$ the extremizers $\Ecal_l$ are finite by C, Lemma 34.
For $L\in\Ecal_l$ fix any continuous cutoff $0\le b_L\le1$
equal to one near $L$ in based oriented loop distance and zero
near all other extremizers. Set
\[
 D_L(r)=p_\gamma(r)\E[b_L(\eta)\mid\ell_\gamma=r],
 \qquad c_0'=\frac1{2|A-B|}.
\]
Throughout $t>0$, $t\to0$ and $x=t/\gamma\to\infty$.
An equivalent for $D_L$ is always local, even for a candidate
which loses after normalization.

\subsection{Approach from Inside}
At a smooth stationary minimum let $J_L,p_L$ be C, (1.5), the
full Hessian weight and its admissible angular fraction.
At a nonstationary minimum $g_L>0,h_L>0$ are the inward
derivative and the second angular derivative on the anchor
pencil of C, (16.1).

\begin{theorem}[Interior Equivalents]\label{intth}
At the minimum,
\[
 D_L(l_-+t)\sim
 \begin{cases}
 p_L J_L&\text{at a stationary minimum},\\
 2c_0'\sqrt{2t/h_L}/g_L&\text{at a nonstationary minimum}.
 \end{cases}
\]
At the maximum, use the $n$ contact heights $d$, side cone
$\mathcal O$, residual $\res$, Gaussian density $f_Z$ and
loss $P$ of Section~\ref{geometry}. Put $E P=d\cdot\nabla P$,
interpreted by radial differentiation. Then
\begin{equation}\label{intformula}
 D_L(l_+-t)\sim
 \frac{c_0'}{|u_2-u_1|\gamma^{n-2}}
 \int_{\mathcal O\cap\{P=t\}}
      f_Z(\res d/\gamma)\frac{\dd\cH^{n-1}(d)}{|\nabla P(d)|}.
\end{equation}
The integral is defined equivalently by radial substitution
\eqref{radial}. It is finite and strictly positive. No limits of
the individual ratios $t^{1/(1-a_i)}/\gamma$ are required.
\end{theorem}

\lead{Proof sketch.}
The heights of all contacts, including uncharged incident anchors,
are variables. Two come from a rigid motion. We vary the others
by changing the driver before \emph{all} contacts. The resulting
coordinates in Section~\ref{charts} resolve the heights separately.
Section~\ref{match} keeps the nonlinear classical length until
after radial integration. The loss increases on the contributing
parts of each ray. Integration removes the centered length noise,
while keeping the joint density of the residual heights.

\lead{Consequence.}
The formula reduces the transition to integration in a fixed
dimension, however slowly the target approaches the endpoint.
Corollary~\ref{mixed} gives a product rule for the order and
a limiting constant whenever the width ratios converge.
For the symmetric four-pole example of C, Section 21.5, the orders
of the density on the two sides of $t=\sqrt\gamma$ are
$t^7/\gamma^2$ and $t^3$, respectively. See Section~\ref{tests}.

\subsection{Approach from Outside}
Write $s=-1$ at $l_-$ and $s=1$ at $l_+$. Use $e_L,C_L$ from
C, (16.5)--(16.7), in ordinary length units. The constants
$I_L>0$, $b_L^*$ and $K_L>0$ below are obtained from a Gaussian
integral with at most two constrained variables in
Section~\ref{outside}.

\begin{theorem}[Exterior Rates and Weights]\label{outth}
There is $\eta_0>0$ depending on the fixed experiment such that,
for $1\ll x\le\gamma^{-\eta_0}$,
\begin{equation}\label{outsharp}
 D_L(l+s t)\sim\gamma^{e_L} C_L(sx)
       \sim \gamma^{e_L} K_L x^{-b_L^*}e^{-I_L x^2}.
\end{equation}
For $x>\gamma^{-\eta_0}$ and $t\to0$,
\begin{equation}\label{outlog}
                 \log D_L(l+s t)=-I_L x^2+o(x^2).
\end{equation}
For all $t$ as above there is also a positive relative equivalent
\begin{equation}\label{finiteresult}
                     D_L(l+s t)\sim\mathcal J_{\gamma,L}(l+s t)
\end{equation}
given in Section~\ref{finite} by finite Gaussian and ordinary
integrations and ordinary differential equations. Its Gaussian
dimension grows at most polynomially in $1/\gamma$.
\end{theorem}

\lead{Proof sketch.}
A growing moment estimate in Section~\ref{power} controls
exceptional mass on the exponential scale required by the
conditioning. We compare with the Gaussian experiment before
integrating out the height constraints. The log error in the
density is small in \eqref{outsharp} and $o(x^2)$ in
\eqref{outlog}. For \eqref{finiteresult} we keep the exact Gamma
density and replace the random slit, terminal content and
distribution-valued field by a large deterministic integral.
This last reduction has a different purpose from a Gaussian
asymptotic expansion.

\lead{Consequence.}
In the power window one compares
$e_L\log(1/\gamma)+I_Lx^2+b_L^*\log x-\log K_L$.
Beyond it a unique least rate decides selection. For ties there,
\eqref{finiteresult} gives moving weights. We do not obtain
fixed-dimensional prefactors or a general limiting split of
equal rates in that range.

\subsection{How to Normalize}
Let $w_L$ denote the corresponding positive equivalents of either
theorem. For every bounded continuous test $b$ one has
\begin{equation}\label{select}
 p_\gamma(r)\sim\sum_L w_L,\qquad
 \E[b(\eta)\mid\ell_\gamma=r]
    =\frac{\sum_L w_L b(L)}{\sum_L w_L}+o(1).
\end{equation}
This also holds with ordinary round Minkowski content included in
the test, assigning twice round arclength to each candidate.
Indeed the fixed-tolerance exceptions in Lemma~\ref{expfix} cost
$O(e^{-c/\kap})$ even after the density factor $1/\gamma$.
All our local equivalents have logarithm $o(1/\kap)$, by
\eqref{outsharp}--\eqref{outlog} and the polynomial lower bounds
below. Use disjoint cutoffs and shrink the neighborhoods, as in
C, Section 20. This proves \eqref{select} once the local results
are established.

\section{Contact Heights and Their Radial Derivative}\label{geometry}
Work in coordinates $L(u)+y\nn$ with unit tangent $\ee$ in the
orientation of the line, $\nn=i\ee$ and $L(0)$ its point nearest
the origin. Write $b_\infty=1-a_\infty>0$. At a maximum use as
contacts all incident finite poles and all other incident anchors,
counting a charged anchor just once. Put the $m$ poles first.
By C, Lemma 34, $m\ge1$, and if $m=1$ at least one other
contact is present. Choose the second contact then at the
uncharged anchor, using $A$ if both occur. At a minimum take
two contacts, using all incident anchors first and filling the
remaining positions by arbitrary distinct points on the line.
A minimum misses every finite pole. In either construction there
are $n\ge2$ distinct abscissas $u_i$.

Write $d_i$ for signed normal heights, and $\mathcal O$ for the
open cone imposing $d_i<0$ at $A$ and $d_i>0$ at $B$, only when
incident. Let $\aff d$ be the affine interpolant at $u_1,u_2$,
\[
 (\res d)_i=d_i-(\aff d)(u_i),\quad 3\le i\le n .
\]
Write $\Pi$ for subtraction of the affine interpolant from a
function. On a real white noise of Lebesgue intensity define
\begin{equation}\label{process}
 W(u)=\int_\R\Pi_u[(v-u)_+^{1/2}]\,\dd\mathcal W_0(v),
 \qquad Z=(W(u_i))_{i=3}^n .
\end{equation}
The density of $Z$ is $f_Z$, taken to be one in dimension zero.
Distinct square-root singularities give nonsingularity. The
increment and growth bounds of C, (16.3)--(16.4) give all local
H\"older exponents below one and
$\|W(u)\|_2\le C(1+|u|)\sqrt{1+\log(2+|u|)}$.

At a pole write $\beta_i=1-a_i,\ p_i^*=1/\beta_i$, and let
$c_i$ be the leading coefficient of $\rho$ there. Put
\[
 B_i=\frac{a_i c_i}{\beta_i}\int_\R(1+v^2)^{-1-a_i/2}\dd v,
 \qquad P_0(d)=\sum_{i=1}^m B_i|d_i|^{\beta_i}.
\]
For one pole let $g$ be the derivative of the pencil through
that pole per unit height at $u_2$. Equivalently,
$g=\int k(u)(u-u_1)/(u_2-u_1)\dd u$ for
$k=\partial_\nn\rho(L(u))$. With just one incident anchor,
$g d_2<0$ on $\mathcal O$ by strict convexity on the pencil.
At the maximum use the two losses
\begin{equation}\label{loss}
 P=P_0-\one_{\{m=1,n=2\}}g d_2,\qquad
 P_{\rm out}=P_0-\one_{\{m=1\}}g d_2 ,
\end{equation}
with $g=0$ if $m>1$. When $m=1,n=3$ the pole lies outside
the anchor segment. Thus $\lambda=(u_3-u_1)/(u_2-u_1)>0$
and the opposite signs imply
\begin{equation}\label{opposite}
 |d_2|+|d_3|\le C(|d_1|+|\res d|).
\end{equation}
In particular a term of order $|\res d|$ can only be dropped
if the residual is small relative to the target deficit.

Choose disjoint smooth radial cutoffs equal to one near the
incident poles. Split $\rho=\rho_0+\sum_{i\le m}\rho_i$ with
$\rho_i$ the corresponding localized weight. Other finite
poles can be excised in fixed balls avoided by the patch.
Write $k_j=\partial_\nn\rho_j(L(u))$. At a minimum use
$m=0$. For any vector $d$ put
\[
 l_0^d=\aff d,\qquad
 l_i^d(u)=(\aff d)(u)+d_i-(\aff d)(u_i),\quad 1\le i\le m .
\]
Here $l_j^d$ denotes a graph height, unrelated to the endpoint $l$.
Define the deterministic length
\begin{equation}\label{proxy}
 \geom(d)=\sum_{j=0}^m
   \int_\R \rho_j\big(L(u)+l_j^d(u)\nn\big)
                       \sqrt{1+((\aff d)')^2}\dd u .
\end{equation}
Only the separate height at each pole changes. The slopes are
the same. This distinction matters when $t$ decreases slowly.

\begin{lemma}[Radial Bounds]\label{geom}
At the maximum put $D=l-\geom$. On $\overline{\mathcal O}$
near zero,
\begin{align}
 |d|&\le C(P+|\res d|),\qquad
 D,\ E D\ \ge cP-C|\res d|, \label{coercive}\\
 D&=P_{\rm out}+O(P_0^{1+c}+|d|^{1+c}
                   +\one_{\{m>1\}}|d|),\label{lossstep}
\end{align}
where the $|d|$ error for $m>1$ may be replaced by
$C(|d_1|+|d_2|)$ plus $O(P_0^{1+c})$. The corresponding
derivative expansion holds with $E P_{\rm out}$. In particular
if $P\asymp t$ and $|\res d|=o(t)$, then
$D=P+o(t)$ and $E D=E P+o(t)$ uniformly.
\end{lemma}
\begin{proof}
The derivative of a localized line integral in signed perpendicular
distance $h'$ from the pole is
$-\beta_i B_i\sgn(h')|h'|^{-a_i}+O(|h'|^{-a_i+\alpha})$
for any sufficiently small fixed $\alpha>0$, uniformly in angle.
Indeed the continuous regular part of $\log\rho$ is H\"older by
C, Section 8.1, and its gradient on annuli is
$O(r^{-1+\alpha})$ by the rescaled Poisson equation with
right side $O(r^{2-2a_i})$ in unit coordinates. Take
$\alpha<\min_i(a_i,2-2a_i)$ below the H\"older exponent and
integrate the gradient error along the line. The same power
bound for the error after angular differentiation of this
distance derivative follows by one more interior estimate,
since rotation about the pole contributes a factor of radius.
The leading homogeneous density times the radial cutoff is
rotation invariant. Integrate from $h'=0$. Here
$h'=d_i/\sqrt{1+((\aff d)')^2}$. The integrals at zero distance
are smooth in the angle. Their sum and the off-pole integral
have a smooth linear term in the first two heights. For one pole
its coefficient in $d_2$ is $g$ for the length. The term in $d_1$
is absorbed since $|d_1|=O(P_0^{p_1^*})$. For two or more poles
both primary heights are $O(P_0^{1+c})$. These estimates persist
under radial differentiation, even on a face $d_i=0$ by keeping
that coordinate zero. Now use \eqref{opposite}, or the strict
sign in \eqref{loss}, and $E P\ge(\min\beta_i)P$.
\end{proof}

For use below put
\[
 V(t,h')=\vol\{d\in\mathcal O:P(d)\le t,\ |\res d|\le h'\}.
\]
It is finite by interpolation and \eqref{opposite}. With
$\beta_0=\min\beta_i$, dilation gives
$V(Mt,Mh')\le M^{n/\beta_0} V(t,h')$ for $M\ge1$.
It is comparable to the volume of the convex set obtained
by imposing each summand of $P$ separately, by the same dilation.

\begin{lemma}[Volume at the Level]\label{volume}
For $0<\gamma\le t$ the integral in \eqref{intformula} lies
between $cV(t,\gamma)/t$ and $CV(t,\gamma)/t$. The portion with
$|\res d|>M\gamma$ is at most $C_N M^{-N}V(t,\gamma)/t$ for
every $N$ and $M\ge1$.
\end{lemma}
\begin{proof}
For almost every unit direction $\omega$ in the cone, let
$b_\omega>0$ solve $P(b_\omega\omega)=t$. For a nonnegative
weight $f$ the radial interpretation is
\begin{equation}\label{radial}
 \int_{\mathcal O\cap\{P=t\}} f\,\frac{\dd\cH^{n-1}}{|\nabla P|}
  =\int_{\mathcal O\cap S^{n-1}}
       \frac{b_\omega^n f(b_\omega\omega)}
            {E P(b_\omega\omega)}\dd\omega .
\end{equation}
Work on open orthants and use the radial Jacobian. Vanishing
coordinates may be omitted. The denominator is between
$\beta_0 t$ and $t$. Integrating radii up to $b_\omega$
bounds the contribution with $|\res(b_\omega\omega)|\le M\gamma$
for unit weight by $CV(t,M\gamma)/t$. Sum dyadic shells with
Gaussian decay. For the lower bound take an affine height in the
strict side cone, scaled so that one summand of $P$ is $t$ and
the others are at most $t$. Such a direction exists by avoiding
the finitely many zero coordinates. Contract the convex set of
separate constraints towards this point by a fixed factor $1/4$.
On the resulting fixed fraction of its volume, $P$ lies between
$ct$ and $Ct$ and $|\res d|\le\gamma$. On each ray thus met,
$b_\omega$ is comparable to the radii in that set and its residual
is at most $C\gamma$. The Gaussian density there is bounded
below. This proves the assertion. In particular the bound is
at least a fixed power of $\gamma$ since the original set
contains a cone sector of radius $c\gamma^{1/\beta_0}$.
\end{proof}

\section{Probability Bounds on a Moving Scale}\label{power}
Here are the inputs from C that need stronger quantifiers.
We give the changes in the estimates explicitly. Write
$N_\eta=c_\kap M_\eta$ for the normalized flat loop content,
$Q_\eta=g^{(1+\kap/8)/2}N_\eta$ for its round version, and
$f_\eta=\int h\,\dd Q_\eta$. The chordal unit before the round
scalar is C, (3.1), with Green density $G_\kap$ in C, (3.4).
We use the future mean in \cite[(3.2)]{ps} as in C, Section 4.
Put $d_\kap=1+\kap/8$, $\alpha_\kap=2-d_\kap$.

There are two uses of a small error scale $a$, with
$H=a/\gamma$. In estimates with $a\to0$ we require
$H\ge\gamma^{-\epsilon_0}$ for some fixed $\epsilon_0>0$.
Write $\mathfrak e_a$ for a bound $C\exp(-cH^2)$, allowing
changes in $c,C$. This absorbs any fixed power of $\gamma^{-1}$.
Our other use takes $a$ a sufficiently small fixed constant.
Then the bound is $C\exp(-c'/\kap)$. We shall take
$\gamma\to0$ with the parameters of the experiment fixed.

\begin{lemma}[High Moments of Chordal Tests]\label{mom}
For $2\le p\le c/\kap$ the bounds for the stochastic coefficient
in C, (3.9), hold in $L^p$ with constants independent of $p$,
including the factor $(1+u^2)^{C}$ there with a fixed exponent.
For the tests of C, Lemma 12, the error is at most $C a$ outside
probability $\mathfrak e_a$, uniformly in the radius and horizontal
location. For smooth tests on a fixed compact in $\HH$, the
absolute error after the Brownian first variation C, (3.2)--(3.3),
is at most $C\|f\|_{C^2}a^{1+c_1}$ outside probability
$\mathfrak e_a$ for some $c_1>0$.
\end{lemma}
\begin{proof}
In the reverse calculation of C, Lemma 9, take the exponential
martingale parameter $1/(4\kap)$. The coefficient of the negative
integral of $U^2/(1+U^2)$ in the log estimate is still at least
three. The random excess $K$ has tail
$\PP(K>y)\le y^{-1/(4\kap)}$ for $y\ge1$ before a fixed
enlargement. Hence any fixed power of $K$ has bounded $L^p$
norm if $c$ is small enough. This proves the stated version of
C, (3.9), which uses only fixed powers in the derivative, time
and late-visit estimates. For clarity the two time factors are
\[
 (1+s/y^2)^{-1/3}
   \begin{cases}1&s\le1,\\ s^{-1}(1+y^{-1/10})&s>1.\end{cases}
\]
Multiply by $C(1+y^{-1})(1+u^2)^C$ for a unit smooth test.
The angular integration uses only fixed polynomial moments
of $u$ by C, (3.5), since Minkowski is applied before raising
to the $p$th power. For a bump of radius $h'$ the Koebe partition
of C, Lemma 12 integrates the derivative factor $1/h'$ over
a preimage of image diameter $O(h')$. It uses the same fixed
powers and the same dyadic summation. Thus the square root of
the integrated bracket of the unscaled coefficient in C, (3.10)
has $L^p$ norm at most $C$. Take $p$ comparable to $cH^2$.
Markov at $\mathrm e$ times the norm and the exponential martingale
bound at fixed bracket give the $Ca$ assertion, including the
mean error $O(\gamma)$.

For the rate, repeat the truncation of C, Lemma 35 at height
$r$, time $1/r$ and $|u|\le a^{1/2}$. The discarded coefficient
has $L^p(\PP;L^2(\dd s))$ norm $O(r^{1/2}+a^2)$.
For small heights integrate $C(1+y^{-1})y^{2/3}(1+y^{-1/10})$.
For late times integrate the square of the late-time factor
after the height integral. For the angular tail take a sufficiently
high fixed angular moment. On the retained region the reverse
maps differ from their zero-driver versions by at most
$C\gamma\sup_{v\le s}|\widehat B_v|(1+\sqrt s/r)$ as in
C, Lemma 35. The Brownian supremum has $L^{jp}$ norm at most
$C_j\sqrt{ps}$ for every fixed $j$. Cauchy estimates cost at
most $Cr^{-2}$ for two derivatives. The derivative modulus
is bounded below by $(1+4s/y^2)^{-1/2}$, by integrating its
logarithm against log height. Consequently the retained
coefficient error has norm at most $Cr^{-C} a^{1/2}$, including
the time integral and evaluation at $u=0$ in the limiting
coefficient. All products use a bounded number of factors,
so one decreases $c$ once. Taking $r$ a sufficiently small
positive power of $a$ and using the bracket argument again
proves the result, since the smooth mean error is $O(\gamma^2)$.
\end{proof}

\begin{lemma}[Fixed Tolerance and Local Comparisons]\label{expfix}
On a fixed compact hitting restriction of the rooted measure,
the following exceptions have mass $O(e^{-c/\kap})$.
\begin{enumerate}[label=(\roman*)]
\item Failure of C, (7.1), with any fixed
$\max a_i<\bbeta<1$ and a sufficiently large fixed constant.
\item Being outside any fixed neighborhood of the graph of
oriented lines, their round arclength measures and their
classical lengths for $(\eta,Q_\eta,f_\eta)$.
\item For the independent centered sphere of Section~\ref{kernel},
a fixed positive deviation of $R^\circ_\gamma$ from $f_\eta$
on the preceding good sets, with $f_\eta$ in a compact positive
interval.
\end{enumerate}
On a fixed rescaled disk hit by the trace the line, side and
smooth mass comparisons of C, Lemma 17 hold to error $C a$
outside mass $\mathfrak e_a$, for a polynomial family of normalized
bump tests. Under similarities the mass of exceptions acquires
the hitting scale to power $\alpha_\kap$.
\end{lemma}
\begin{proof}
For (i) use the fixed capacity cutoff in C, Lemma 16. On the
unit disk the centered bump functional has bracket norm bounded
as in Lemma~\ref{mom}, hence terminal $L^p$ norm $O(1)$ for
$p\asymp c/\kap$. For instance split the tail at bracket norm
$Cy^{1/2}$ and integrate the resulting bound
$(C'/C)^{2p} y^{-p}+2\exp(-c'y/\kap)$ for $y\ge1$, using moment
$2p$ and then terminal moment $p/2$. The mean is uniformly
bounded by the axis integral and C, Lemma 12. Thus the unit
ball tail at $C_0 u$, $u\ge1$, is at most
$Ce^{-c/\kap}u^{-c'/\kap}$. Similarity and the summable
shell nets of C, Lemma 16 prove (i). Applying the same argument
at threshold $a^{-j}C_0$ if necessary shows that polynomial
mass factors cause no difficulty.

For the comparison use the annular transfer C, (7.4).
The lower bound on auxiliary mass has exponential failure
at fixed tolerance by Lemma~\ref{mom} and the full path
large deviation upper bound of \cite[Theorem 1.2]{ap} used
in C, Section 7. The band estimate C, (5.1) now has right side
$C a(1+|\log |w||)^2$ on any band of logarithmic width
$M\log(1/a)$. Indeed the stationary sine density gives
$\|\cot(X/2)\|_p\le C\gamma\sqrt p$ for $2\le p\le c/\kap$. The beta ratio for the $p$th absolute moment is
\[
 \frac{\Gamma((p+1)/2)\Gamma((8/\kap+1-p)/2)}
 {\Gamma(1/2)\Gamma((8/\kap+1)/2)} .
\]
Use integer even moments, the Gamma recursion and monotonicity.
The weighted sum of driver oscillations in C, (5.2), has the
same bound. The escape exceptions C, (5.3), already have
exponential decay in $1/\kap$. The strip proof of C, Lemma 15,
with the outer band enlarged to make the end error $O(a^3)$,
now gives C, (6.1)--(6.2) with $a$ replacing the error scale.
For the two directions use a bump at $i$ of radius $C'a$
with $C'$ large enough that its axis mass exceeds twice the
error of Lemma~\ref{mom}. Thus on a fixed band the arms are
opposite to within $Ca$. The remaining pullback of each test
and the orientation argument in C, Lemma 17, give the asserted
comparison. To see the correct orientation it suffices to use
a fixed tolerance in ordered distance. This has exponential
failure by C, Proposition 7 and the ordered arm argument at the
end of C, Lemma 14, using the averaged radial likelihood in that
proof. Orders of visits on a shrinking scale are not required.

For (ii) first use fixed smooth tests on a large fixed disk.
The remaining round measure at the root and the singular parts
of the length cost $O(r^{\bbeta-\max a_i})$ on radius $r$
balls by (i). Approximation on the complement gives (ii) by
compactness. For (iii) Nelson's inequality
\cite[(1)]{nel} applied to Wick chaos at coupling
$\gamma\sqrt{p-1}$ gives an $O(\gamma\sqrt p)$ bound for its
deviation from one in $L^p$ for a probability with a common
positive ball exponent. This follows from the two-point formula
at the larger coupling as in C, Lemma 20. Use a sufficiently
small multiple of $1/\kap$ depending on the tolerance and transfer
by C, Lemma 19, using its fixed $L^2$ bound. This proves (iii).
\end{proof}

Two refinements will be used. On all dyadic scales down to
$a^K$ in a fixed physical region, comparison applies
simultaneously on enlarged grid disks, since the union loss is
polynomial. The Fourier argument of C, Lemma 37 gives uniformity
for all bounded rescaled $C^6$ tests. Normalize each cut-off
Fourier mode by $C(1+|j|)$, keep $|j|\le a^{-2}$ and sum the
$O((1+|j|)^{-6})$ coefficients. The discarded uniform tail is
$O(a^8)$. 
Coherence at consecutive scales costs $O(a)$ in angle by two
separated trace points in the overlap and the common side test.
Consequently the slope relative to the macroscopic comparison
line costs $O_K(a(1+|\log a|))$. Second, on a fixed compact
hitting restriction we may require proximity of $Q_\eta$ in
bounded Lipschitz distance to the corresponding round line
measure to within $Ca^\zeta$ for some $\zeta>0$ except for
mass $\mathfrak e_a$. Indeed truncate beyond $a^{-\delta_1}$,
rescale that disk and use a smooth partition of mesh
$a^{6\delta_1}$ before rescaling, as in C, Lemma 18.
The tail is $O(a^{\delta_1\bbeta})$, interpolation costs
$O(a^{5\delta_1})$, and the comparison errors including
realignment of the two lines cost at most
$Ca^{-17\delta_1}(a+\kap|\log a|)$, for $\delta_1=1/100$.
This works for all bounded Lipschitz tests simultaneously
because only the coefficients of the partition vary.

\section{A Distant Mark and Local Coordinates}\label{charts}
We explain the quantitative comparison on a neighborhood of one
extremizer. Constants denoted by $c$ in positive powers can
decrease finitely often. The small parameters are chosen in the
order specified at the end of Section~\ref{match}. Write
\[
 R=a^{-\omega},\qquad R\le q\le2R,\qquad \lambda_0=a^K,
\]
where $\omega>0$ is small and $K$ is large and fixed. We use
$\lambda_0$ for smoothing the side of a loop, independently of
$\lambda$ in \eqref{opposite}.

\subsection{Inserting the Mark}
Choose a smooth nonnegative planar test $\chi$ supported near
the segment $1<u<2$ of the positive real ray with a positive
margin at its ends and $\int\chi(u)\dd u=1$. In coordinates
about $L(0)$ test $N_\eta$ against $R^{-1}\chi(\cdot/R)$.
On loops converging to $L$ in the patch the resulting mass
is $1+o(1)$ outside an exception $\mathfrak e_a$.
Indeed compare the lines on a fixed disk and the disk of
radius $4R$ using Lemma~\ref{expfix}. Two separated points on
the smaller disk bound the angle difference by $O(aR)$.
Their orientations agree by the side test. The rescaling
contributes $R^{d_\kap-1}=1+o(1)$. The same argument gives a
bound between $1-\epsilon$ and $1+\epsilon$ by first shrinking
the fixed patch. The exceptions weighted by the mark still
cost $\mathfrak e_a$, by C, (7.2) with the tail proved above
and Cauchy--Schwarz.

Apply C, (4.4). In tangent and normal coordinates the reference
straight line now has graph $y=A_0+B_0u$. Denote the pair by
$v=(A_0,B_0)$ and the corresponding oriented unit-speed line
based at its point nearest the original plane origin by $L_v$.
The mark is $L_v(q)$, the direction of its outgoing arm is the
tangent of $L_v$, and the remaining random experiment is the
same rotated two-arm law as in C, Section 17. The density factor
apart from the test and arm law is
\begin{equation}\label{position}
 (c_0'+o(1))(1+B_0^2)^{-3/2}
       \dd q\,\dd A_0\,\dd B_0 .
\end{equation}
Indeed plane area at fixed angle is $\dd q\,\dd s'$ for
signed offset $s'$, and $\dd s'\,\dd\theta$ gives the displayed
Jacobian. The constant is the limit of $c_\kap/(2\pi)$ divided
by the separating mass. The marked point lies on the chosen
end up to the stated errors. To verify this last assertion,
use the two arm comparisons at scale $R$, including the order
of the arms at fixed tolerance after dividing by $R$, and the
common side tests. The outgoing reference line through the mark then
agrees with the large comparison line to angle
$O(a(1+\log R)^2)$ and offset $O(aR(1+\log R)^2)$ by two
separated points on the outgoing ray and orientation. The
logarithms allow for the fact that the reference angle is
measured at capacity one, by C, (5.1). This puts the line
parameters within $O(aR(1+\log R)^2)$ of the small comparison
line on the fixed disk and $q$ in the stated interval by
the margins of $\chi$. Conversely, on the contributing sets
$v\to0$ the test is $R^{-1}(\chi(q/R)+o(1))$ uniformly. For
upper bounds use $C/R$. All transfer losses are polynomial.

\subsection{A Coupling with the Pinned Gaussian Field}
Use the smoothed height $d_i$ of C, (18.1), at each contact.
For reference, it is the vertical translation for which a
smooth radial probability bump of radius $\lambda_0$ centered
on the translated point sees half its mass on the left. Take
the bump positive on the open disk. In the marked chart let
$u'=j_v(u)$ denote the old abscissa of the point on the
straight graph with abscissa $u$. This is an affine function
of $u$ with slope $\sqrt{1+B_0^2}$ and constant term $O(|v|)$,
independent of $q$. Set $W_v(u)=\sqrt{1+B_0^2}\,W(j_v(u))$.
We evaluate $\res$ or $\aff$ on functions at the $n$ contacts.

\begin{lemma}[Height Coordinates]\label{coords}
On a sufficiently small fixed patch, up to joint errors
$\mathfrak e_a$, we can use the actual heights as integration
variables with the following properties.
\begin{enumerate}[label=(\roman*)]
\item Write the incoming driver as a residual Gaussian process
plus $n-2$ independent standard coordinates $z$.
The field $W$ in \eqref{process} can be coupled so that
$Z=Z^\perp+M z$ with a fixed nonsingular matrix $M$,
independent of $q$. Empty matrices have determinant one.
Uniformly,
\begin{equation}\label{coordinate}
 \res d=\gamma\res W_v+O(a^{1+c}),\qquad
 |d_i-A_0-B_0 u_i|\le C a R^C .
\end{equation}
The signs are those of the heights except in
$|d_i|\le C\lambda_0$.
\item For $|z|\le C_1 H$ there is a differentiable replacement
map coinciding with the true heights outside the joint exceptions.
Its absolute determinant in $(A_0,B_0,z)$ is
\begin{equation}\label{det}
  \gamma^{n-2}|u_2-u_1|\,|\det M|(1+O(|v|+a^c)).
\end{equation}
It is injective on a sufficiently small box. On good residual
data the image covers $d=o(1)$ with $|\res d|\le C_2 a$,
taking $C_1$ large depending on $C_2$. The residual exceptions
also have probability $\mathfrak e_a$.
\end{enumerate}
\end{lemma}

\begin{proof}
The comparisons of Section~\ref{power} apply in moving
coordinates. One can transfer the grid events by integrating
the marking identity over a unit disk and including all disks
at distance $O(R)$ and all needed scales in a polynomial grid.
An event for the angularly normalized arm pair then has constant
probability under translation of the mark. For the spherical ball
bound one can also work jointly with \eqref{position}. Fixed
physical patches admit the local comparisons by the same grids.
From the proof of C, Lemma 37, the height exists uniquely in the
patch. More precisely the tilt error on radius $r\ge\lambda_0/10$
relative to the moving line is $O(aR^C(1+|\log a|))$.
Two intersections on one vertical have height difference at most
this factor times $\lambda_0$, since above that scale their slope
would contradict the tube comparisons. In scaled coordinates the
left side on a ball about an intersection differs from a tilted
half-plane by area of that same small order. This controls the
convolution and its first derivatives. Its vertical derivative
at half mass is bounded below by $c/\lambda_0$. For velocity $V$
the resulting height velocity is
\[
 V_y-B_0 V_u+
 O\big((aR^C(1+|\log a|))\|V\|_\infty
                       +\lambda_0\|DV\|_\infty\big),
\]
evaluating the main term at the center. This follows by
integrating the divergence of the moving bump as in C, (18.1).
In particular a unique intersection of the trace with the vertical
is unnecessary.

In the unmoved coordinates the incoming fluctuation is
\[
 H_q(u)=2\int_0^{(q-u)/4}\!\sqrt{q-u-4s}\dd B_s
                   -\chi_\gamma(\log(q-u))(q-u)a_\gamma(\log(q-u))
\]
for $u<q$, extended by zero above $q$. Here the cutoff and
slit angle are C, (17.4), with the band now of width
$M_0\log(1/a)$ for a large constant $M_0$. The angular derivatives
through order two are bounded by $CH(1+|\log(q-u)|)^2$
on that band. Uniformly for $u$ near all contacts, the height
of each incoming visit is $\gamma H_q(u)+O(R^C a^{1+c})$.
To verify the rate, divide the half-plane preimage by $\sqrt q$.
Visits in question are in a fixed interior compact about $i$
by C, (6.1). The chordal escape estimate
\cite[Theorem 4.6]{ap} places all such visits before fixed
rescaled time outside $O(e^{-c/\kap})$. On that interval the
Brownian supremum and $1/3$-H\"older norm are at most $CH$
outside $\mathfrak e_a$ by Gaussian increments on dyadic meshes.
In C, (17.1)--(17.2), the time error for relative height
$w\ge a$ is $O(a^2|\log a|)$, since the centered real part is
$O(a)$. The missing interval costs $O(a^2)$ after multiplication
by $\gamma$. The normalized slit map differs from squaring in
scaled $C^2$ on this compact by $O(a(1+\log R)^3)$, by
C, (6.1). Evaluating the first-order height at the projected
abscissa instead of the perturbed one costs a further positive
power by the same H\"older bound. Undoing the scale multiplies
by $q$. This gives the claimed rate, with only polynomial
losses in $R$. In the moved chart the displacement becomes
$\gamma\sqrt{1+B_0^2}H_q(j_v(u_i))$ to this accuracy, by
projection along the tilted graph.

Use $v'=q-4s$ in the stochastic integral, extending the resulting
white noise independently to $v'>q$. After affine subtraction
the omitted Gaussian kernel on a fixed compact has $L^2$
norm $O(1/q)$, including one derivative, by Taylor expansion.
The angular term there has second derivative at most
$CH(1+\log q)^2/q$. Affine functions are annihilated also after
affine reparametrization. These facts prove \eqref{coordinate},
since $\omega$ can be chosen sufficiently small and then
$c$ decreased. Uniform Gaussian bounds follow by the same
increment estimates or by integrating one more derivative in
the smooth tail.

\lead{Moving every contact after the driver perturbation.}
Choose constants $D_2>D_1>\max_i u_i+10$ and support smooth
controls $h_j$ where $D_1<q-4s<D_2$. Their derivatives are
orthonormal in $\dd s$. Translation in $s$ is the only dependence
on $q$. Require the residuals of the columns
\[
 2\int\sqrt{q-u_i-4s}\,\dot h_j(s)\dd s
\]
to form an invertible matrix $M$. Indeed a linear dependence
would give a combination of the functions $\sqrt{v'-u_i}$
constant on the common interval, by testing against derivatives
of bumps. Continue to the largest branch point and differentiate
to remove its coefficient, then repeat. Gaussian projection
gives $z_j=\int\dot h_j\dd B$ and $Z=Z^\perp+M z$ exactly.

Put $T=(q-D_1)/4$. In half-plane coordinates the contact
patches have squared imaginary height $q-u_i+O(1)+O(a R^C)$,
strictly above $4T$ by a fixed margin, increasing $D_1$ if
necessary. Before $T$ no trace can reach them, since
$(\Im g_s)^2\ge(\Im g_0)^2-4s$. After $T$ all shifted drivers
have identical increments. Fix a good reference $|z^0|\le1$
as in C, Lemma 39. Such a choice fails on residual mass
$\mathfrak e_a$ by Fubini, and can be made by independent
Gaussian trials. Transport the local arcs by
$(Z_T^z)^{-1}Z_T^{z^0}$ in the slit chart, where
$Z_T^z$ denotes the centered forward map. This gives the
replacement on the whole box. Loewner concatenation identifies
it with the actual visits for almost every parameter, with
patches slightly enlarged to cover all inverse images.

Here the estimates for a growing $T$ are important. On the
patches, the reciprocal squared height is at most
$(q-u_i-C-4s)^{-1}$ up to $T$. Its integral is $O(1+\log q)$.
Gronwall therefore costs only a fixed power of $q$. The same
holds for the inverse flow by its increasing log height
equation. More explicitly the reverse derivative factor is
bounded by the ratio of final to initial height, at most
$C\sqrt q$. The forward terminal heights stay bounded below
by the margin. Cauchy on starting disks of radius $c/\sqrt q$
and on terminal disks of fixed small radius gives polynomial
losses for two spatial derivatives. Differentiating the
integral equation once and twice in the actual driver
amplitudes $\gamma z$ costs polynomial factors as well. The first variation solves a linear equation with this
Gronwall factor, and the second has a forcing term
bounded by $C|\Im Z_s|^{-3}$ times products of first variations.
The supremum of the reference driver through $T$ is
$O(a\sqrt q)$ on the good event. Hence the transports differ
from the identity by $O(aR^C)$ in $C^2$ and their derivatives
in $\gamma z$ differ from the zero-driver ones by $O(aR^C)$.
All assertions persist on smaller physical patches.
At zero driver the normal velocities are the columns above,
by solving $b_s'=2b_s/(q-u_i-4s)-\dot h_j(s)$ backwards
with $b_T=0$ and multiplying $b_0$ by $2\sqrt{q-u_i}$.

Transport preserves the two-point slope and half-plane estimates
with additional error $O(aR^C)$ by Taylor expansion on each
disk, even when the displacement exceeds $\lambda_0$. The
height derivative calculation shows that the derivative in
$(A_0,B_0,\gamma z)$ differs from the constant matrix with
columns $1,u_i$ and the displayed velocities by
$O(|v|+a^c)$, giving \eqref{det}. A potential issue here is
rotation about the distant mark. Our motion rotates the entire
reference line about the plane origin and translates its
offset, so its velocity on the contact patches is bounded.
Integrating the derivative on the convex box proves injectivity.
For coverage first solve the first two heights for $v$ at each
$z$ by the small Lipschitz perturbation of their invertible
linear map. At $z=0$ the residual is $O(a)$ by
\eqref{coordinate} at the reference and transport over
$|z^0|\le1$. At fixed first two heights its derivative in
$\gamma z$ is $M+O(|v|+a^c)$. The image of the box therefore
covers the stated residual ball by the inverse function theorem
and the boundary distance.
\end{proof}

\section{Length After Fitting the Contact Heights}\label{match}
For a function $U$ with values at the contacts write
$l_j^U=l_j^{(U(u_i))}$. Put
\[
 T(W)=\sum_{j=0}^m\int k_j(u)\,[W(u)-l_j^W(u)]\dd u .
\]
The integral converges in all finite moments, by C, (16.4)
and the local H\"older estimates. At a minimum it is $\int k W$.
At a maximum with all additional pole residuals set to zero it
is also $\int kW$. Its value away from that constraint depends
on the chosen localization.

\begin{lemma}[Uniform Centering]\label{centering}
On the patch of Lemma~\ref{coords}, outside joint exceptions
$\mathfrak e_a$, there is a nonnegative residual random variable
$J$ with Gaussian tails, independent of $z$, such that
\begin{align}
 |f_\eta-\geom(d)-\gamma T(W)|
       +|\res d-\gamma Z|
   &\le C a^{1+c}+C\gamma |v|^c(J+|z|),\label{center}\\
 |Z|+|T(W)|&\le C(J+|z|).
\end{align}
The constant and tail bound are uniform in $q$. On the same
events $|v|\le C(|d|+aR^C)$. We may require $J,|z|\le C H$.
\end{lemma}
\begin{proof}
We keep track of the errors in replacing the curve by several
nearby lines. A single straight-line approximation at accuracy
$o(t)$ would give no control at the density scale $\gamma$.

\lead{Smooth tests.}
For a planar test $U$ with derivatives through order four
bounded by $D(1+|w|)^{-1-b_\infty-j}$ at order $j$,
in physical coordinates, the integral against the moved flat
measure differs from that on the moving line by
\begin{equation}\label{smoothformula}
 \gamma\int \partial_{n_v}U(L_v(u'))H_q(u')\dd u'
       + E_+(U)+O(DR^C a^{1+c_2}).
\end{equation}
Here $n_v$ is the moving unit normal and $E_+$ is the outgoing
error. We apply this to smooth weights off the poles and
localized annuli. For annuli near a contact the outgoing
term vanishes. For the fixed smooth off-pole weight it is
$O(aR^{-b_\infty/2}+R^C a^{1+c_2})$.

Here are details upgrading C, Lemma 36. In the mark chart the
decay norm increases by at most $CR^{5+b_\infty}$ by the
triangle inequality. Use the band of Section~\ref{charts} and
the annuli $|w|\asymp e^j$ of the half-plane. The pulled-back
norms after scaling are bounded by
\[
 C D R^C e^{d_\kap j}(1+e^{2j})^{-1-b_\infty}.
\]
This follows by differentiating the logarithmic chart of
C, (6.1) on the sector of C, Lemma 27. Multiplication by
$e^{d_\kap j}+e^j$ leaves a summable series with exponential
tails uniform in $\kap$ for $d_\kap-1<b_\infty/2$.
On full annuli the change in these bounds for the test
difference from the limiting square-map test gains $Ca^{1/2}$
by C, (6.1), since $|j|\le C(1+|\log a|)$.
Apply Lemma~\ref{mom} conditionally on the slit to each
annulus. The Brownian coefficient for the test difference
costs its norm times $Ca$, by the Gaussian tail. Each
replacement of the scaling power $d_\kap$ by one costs
$C\kap |j|$ relative to the larger factor. The axis integral
is computed in physical radius using C, (6.2). Taylor's
theorem leaves an error bounded by $CDR^C a^2$ times a fixed
power of $1+|\log a|$. The first terms give exactly the angular
and stochastic terms of $H_q$, as in C, (13.4).
Taking $M_0$ sufficiently large makes the partial annuli and
the cut-off tails negligible by geometric summation, using
the round ball bound at the two ends for the original measure.
For the outgoing arm resample conditionally on the other arm
for the radial test $r'\mapsto U(L_v(q+r'))$ as in C, Lemma 28.
Its first variation is zero. Its difference from the angular
test is bounded on the good band by
$Ca(1+q)^{-b_\infty/2}(1+r')^{-1-b_\infty/4}$
for the fixed off-pole weight. The radial majorant has bounded
integral by the same radial estimate with exponent $b_\infty/4$.
These arguments give \eqref{smoothformula}. We may use a
polynomial mesh for $v$, interpolating by the first derivatives
of the tests, the ball bound and the bound on $H_q$. More
explicitly, on the truncated band all Lipschitz constants
and total masses cost fixed powers of $a^{-1}$, so a finer
fixed power mesh costs $O(a^3)$ and preserves $\mathfrak e_a$.
The flat-to-round extra factor $g^{(d_\kap-1)/2}$ on the
retained physical disk costs $O(\kap(1+|\log a|))$ in
integral against the original weight. The outer tail is
$O(a^{M_0(\bbeta-a_\infty)})$ by C, (7.1), up to a fixed factor.
At the distant mark the removed inner ball costs
$O(R^C a^{M_0\bbeta})$. These estimates justify using $\rho$
in the flat computation.

\lead{Fitted lines on the outer annuli.}
Remove balls of radius $a^\nu$ at the incident poles with
smooth radial cutoffs. The needed norms in \eqref{smoothformula}
and for two line derivatives are bounded by $Ca^{-J_0\nu}$
for a fixed $J_0$, for example $20$, by the elliptic estimates
of C, Section 9.1. The smoothed heights differ from the moving
straight heights by
$\gamma U_v(u_i)+O(R^C a^{1+c_3})$, where
$U_v(u)=\sqrt{1+B_0^2}\,H_q(j_v(u))$, by the pre-subtraction
estimate of Lemma~\ref{coords}. Subtract the integral along
the graph $l_j^d$ in place of the moving line. The variation
of the arclength integral along a straight line under vertical
velocity $b(u)$ is
\[
 \int \partial_{n_v}U(L(u)+(A_0+B_0u)\nn)\, b(u)\dd u .
\]
Indeed the tangential part, including the speed variation,
is a total derivative whose boundary values vanish by decay.
Using $\dd u'=\sqrt{1+B_0^2}\dd u$ in \eqref{smoothformula},
the remaining term for weight $\rho_j$ with its cutoff is thus
$\gamma$ times
\begin{equation}\label{fitted}
 \int \partial_{n_v}\rho_{j,\mathrm{cut}}
       (L(u)+(A_0+B_0u)\nn)\,[U_v(u)-l_j^{U_v}(u)]\dd u .
\end{equation}
The Taylor errors cost at most
$Ca^{-J_0\nu}R^C(a^{1+c_2}+a^{1+c_3}+a^2)$.
The same line slope is used on every patch in \eqref{proxy}.
Using a horizontal line in place of a tilted one here would
leave an error depending on the size of the target shift.

\lead{The inner annuli.}
At radius $r'\in[\lambda_0,a^\nu]$ about pole $i$, compare
directly with the graph $l_i^d$. This graph meets the smoothed
center exactly and its slope differs from the moving slope by
$O(aR^C)$. The proof of C, (18.3), now gives error
$Ca R^C(1+|\log a|)(r')^{\beta_i}$. Indeed the scaled test
has bounded $C^6$ norm after multiplication by $(r')^{a_i}$,
and the coherent local line differs by at most the indicated
slope error in rescaled coordinates. If either support is met,
the vertical intersection is within $Cr'$ by the slope bound.
The replacement of $(r')^{d_\kap}$ by $r'$ has smaller error.
Below $\lambda_0$ use $C\lambda_0^{\bbeta-a_i}$ for both
weighted masses. Summing gives a gain $a^{\nu\min\beta_i}$
over the original error factor $aR^C(1+|\log a|)$.

\lead{Removing affine functions and cutoffs.}
The bracket in \eqref{fitted} kills all affine functions,
including their compositions with $j_v$. Replace $H_q$ therein
by $W$. The angular error on $|u|\le q/4$ after affine
subtraction is at most $CHq^{-1}(1+\log q)^2(1+|u|)^2$,
with the same derivative bound on fixed compacts. Outside this
range use $CH(1+|u|)(1+\log(2+|u|))^2$ as in C, Lemma 29.
After the additional subtraction at each pole the error
vanishes there. The resulting integral costs at most
$CH q^{-b_\infty}(1+\log q)^3$. For the Gaussian extension
on white noise $v'>q$, use the same inner estimate. The restricted kernel after subtraction has norm bounded by
$C(1+|u|)^2/q$ by Taylor expansion, with the analogous first
derivative bound on fixed compacts. The outer estimate follows
from the growth bound for \eqref{process}. Uniformity over
motions follows on the inner range by bounding the supremum
of the second derivative of the unpinned tail kernel integral
on $|u|\le q/2$ by its value at zero and the integral of the
third derivative. Their $L^p$ bounds are $C\sqrt p/q$ and
$C\sqrt p/q^2$. On the outer range use the growth estimate on
dyadic blocks given below. Thus these errors, multiplied by
$\gamma$, have a positive power gain over $a$.

For detail on that estimate, the field on a block
$|u|\le2D',\,D'\ge2$, divided by $D'$, has supremum with
$L^p$ norm at most $C\sqrt{p(1+\log D')}$, $p\ge2$.
Interpolate at two points separated by $D'$ first. The
remainder divided by $D'$ has the fixed-interval law by white
noise scaling, also with an arbitrary white noise cutoff after
rescaling. Its increments have squared norm bounded by
$Cr^2(1+|\log r|)$ at distance $r$ by C, Section 16.1. A dyadic
mesh gives the stated supremum bound, since maxima over $2^j$
Gaussian increments cost $C\sqrt{p+j}$ times their maximal
standard deviation. Restore the two values using the growth
bound. The same proof bounds H\"older norms of any fixed order
$\alpha_0<1$ on the rescaled blocks. It applies after projecting
off the finitely many controls since projection contracts
increment norms. Summing block norms divided by
$(1+\log D')^3$ over dyadic $D'$ gives a variable with
$L^p$ norm $C\sqrt p$. We include the residual version in $J$.
The contribution of the removed coordinates satisfies the same
deterministic bounds times $|z|$ by Cauchy--Schwarz.

Choose $\max a_i<\alpha_0<1$. The bracket at each pole
vanishes at $u_i$, giving an integrable majorant
$C(J+|z|)|u-u_i|^{\alpha_0-1-a_i}$, also on cutoff annuli.
At infinity use $C(J+|z|)(1+|u|)^{-1-b_\infty}$
times a fixed logarithmic power. Removing radius $a^\nu$
therefore costs $C(J+|z|)\sum_i a^{\nu(\alpha_0-a_i)}$.
Changing $v$ to zero in the resulting integrals costs
$C(J+|z|)|v|^c$. Omit radii below $|v|^\xi$ and above
$|v|^{-\xi}$ by the majorants, and on the remainder use the
H\"older estimate for the argument shift and the mean value
theorem on the weight, losing at most $|v|^{-C\xi}$.
Take $\xi>0$ sufficiently small. The same argument at the
finitely many evaluations bounds $\res W_v-Z$.
This proves \eqref{center}.

For the order of choices, first take $K,M_0$ sufficiently large
for all tail errors, in particular $K(\bbeta-\max a_i)>5$.
Choose $J_0\nu<\min(c_2,c_3,1)/4$. All powers $R^C$ above
have fixed exponents independent of $\omega$ for $0<\omega<1/10$.
Take $\omega$ sufficiently small to absorb these losses, including
in the inner annuli, and only then use the gains $R^{-b_\infty/2}$
and $R^{-1}$ from sending the mark away. The final positive
exponent can be very small. Gaussian tails allow $J\le CH$
outside $\mathfrak e_a$.
\end{proof}

\Needspace{8\baselineskip}
\section{The Sphere Density on a Moving Scale}\label{kernel}
Let $X$ be the mean-zero round Gaussian free field, with covariance
$G(x,y)=-\log(|x-y|/2)-1/2$ in unit sphere coordinates.
Use Wick products in this covariance. Put
\begin{align*}
 \mu&=\Lambda h^2\dd A_g/\delta,\qquad
 Z_0=\int{:}e^{\gamma X}{:}\dd\mu,\quad U=X(\mu),\\
 \lik_\gamma&= Z_0\exp\{-\delta(\log Z_0-\gamma U)/\kap\},\\
 R^\circ_\gamma&=e^{-\kap(\log2-1/2)/4}
           \int h{:}e^{\gamma X/2}{:}\dd Q_\eta\,/\,\sqrt{Z_0}.
\end{align*}
The field law is weighted by $\lik_\gamma/\E\lik_\gamma$.
Independently multiply $R^\circ_\gamma$ by
$\sqrt{A_\gamma/(\delta/\Lambda)}$, where the area is Gamma
of shape $\delta/\kap-1$ and rate $\Lambda/\kap$. This is
the centered representation C, Lemma 19. The uniform $L^2$
bound for the weight uses \cite[Section 5.1, (5.6)]{lrv}.
In particular, defining
\begin{align}
 q_\gamma(v)&=\frac{2\gamma(\delta/\kap)^{\delta/\kap-1}
                   e^{-\delta/\kap}}{\Gamma(\delta/\kap-1)}
   e^{-2\gamma v-(\delta/\kap)(e^{2\gamma v}-1-2\gamma v)},\label{exactq}\\
 J_r(\eta)&=\frac{\E_X[\lik_\gamma q_\gamma(
            \gamma^{-1}\log(r/R^\circ_\gamma))]}
                  {r\,\E_X\lik_\gamma}, \label{jr}
\end{align}
the integrand against the normalized loop law is $J_r/\gamma$.
Thus the only smoothing in the next calculation comes from a
variable already in the experiment.

Write $\lik_*=\exp[-\delta(\int{:}X^2{:}\dd\mu-U^2)/2]$.
By C, Corollary 32 and its proof, $\E\lik_\gamma\to\E\lik_*>0$
and under the normalized limiting tilt the field is Gaussian.
For $\nu_\eta=hQ_\eta/f_\eta$ define
\[
 S_\eta^2=f_\eta^2\left(\frac1{4\delta}
      +\frac14\var_*(X(\nu_\eta)-U)\right).
\]
Write $S_L$ for the value at round line measure, so that
$S_L=l\sigma_L$ in C, (15.2). Denote the centered normal density
with standard deviation $s'$ by $\phi_{s'}$.

\begin{lemma}[Multiplicative Comparison]\label{sphere}
Uniformly on the ball bound of Lemma~\ref{expfix} with $f_\eta,r$
in a fixed compact positive interval, for $|r-f_\eta|\le C a$,
\begin{equation}\label{densitycompare}
 J_r(\eta)=(1+o(1))e^{O(a+a^3/\kap)}
     \phi_{S_\eta}\big((r-f_\eta)/\gamma\big)+O(\mathfrak e_a).
\end{equation}
For larger gaps $J_r\le C'\mathfrak e_a$. For all gaps in
the compact interval $J_r\le C'e^{-c'(r-f_\eta)^2/\kap}$.
On the marked patch, outside the same scale of exceptions,
\begin{equation}\label{varrate}
 |S_\eta-S_L|\le C(a^c+|v|^c).
\end{equation}
\end{lemma}
\begin{proof}
By Nelson's inequality at $p\asymp H^2$, the Wick integrals
against $\mu$ and $\nu_\eta$ have remainders after degree $j$
bounded by $C_j a^{j+1}$ in $L^p$ for $j=0,1,2$.
Indeed the two-point remainder at coupling $\gamma\sqrt{p-1}$
is bounded in squared norm by the integrated exponential Taylor
remainder of order $j+1$ in the covariance. Both probabilities
have common power bounds and thus uniformly integrate small
exponential moments of $|G|$ against either variable. This
also bounds the individual chaos terms. On taking a fixed
enlargement of all bounds, outside $\mathfrak e_a$,
\[
 \log(\lik_\gamma/\lik_*)=O(a+a^3/\kap),\qquad
 \log(R^\circ_\gamma/f_\eta)
    =\tfrac\gamma2(X(\nu_\eta)-U)+O(a^2).
\]
The omitted sets have the same type of bound after weighting,
by the uniform $L^2$ estimates for both tilts. For
$|\gamma v'|\le C'a$, Stirling and Taylor in \eqref{exactq}
give $q_\gamma(v')=\phi_{1/(2\sqrt\delta)}(v')
\exp O(\kap+a+a^3/\kap)$. The argument may be replaced by
$(r-f_\eta)/(\gamma f_\eta)-(X(\nu_\eta)-U)/2$ at the same
logarithmic cost. Integrate the two Gaussians, keeping the
Jacobian $f_\eta/r=1+O(a)$. Restoring the omitted sets costs
$\mathfrak e_a$ since $a^3/\kap=o(H^2)$. For larger gaps use
the degree-zero estimates at a small multiple of the gap and
the global bound from \eqref{exactq} on its complement. This
also proves the last envelope. For intermediate gaps apply
the degree-zero bound directly with $p$ a small multiple of
$(r-f_\eta)^2/\kap$. It needs no union over tests or lower
power bound on $H$. Use boundedness for gaps $O(\gamma)$.

For \eqref{varrate} use the quantitative bounded Lipschitz
estimate of Section~\ref{power}. Multiplication by $h$ and
normalization preserve a positive power of that rate, by
truncation at a small power of the distance in bounded Lipschitz
metric, using the common ball bound and polynomial derivative
bounds. For the Green norm of the difference, cut out the diagonal
at another small power, using the common positive exponent on
balls to control the removed logarithm. The remaining kernel
has Lipschitz norm polynomial in the inverse cutoff. The limiting
tilt contracts the Gaussian norm, by the nonnegative covariance
operator in C, Corollary 32. The comparison line differs in
parameters from $L$ by $O(|v|+aR^C)$ as above. This proves
\eqref{varrate}.
\end{proof}

\subsection{Bookkeeping for Changes of Variables}\label{book}
We record how we will apply Lemmas~\ref{coords}--\ref{sphere}.
When $|\res d|\le C_2a$, set
\[
 z_*=M^{-1}(\res d/\gamma-Z^\perp),\qquad
 W^*=W|_{z=z_*}.
\]
The solved $z$ satisfies
\begin{equation}\label{solved}
 |z-z_*|\le C a^{1+c}/\gamma+C|v|^c(J+|z|).
\end{equation}
On the original good set the transformed volume and the
Gaussian weight of the controls, including the density factor,
are, apart from the normalized longitudinal mark test,
\begin{equation}\label{measure}
 \frac{(c_0'+o(1))\vphi_{n-2}(z)}
 {|u_2-u_1|\,|\det M|\,\gamma^{n-1}}
        J_r(\eta)\,\dd^n d ,
\end{equation}
where $\vphi_j$ is the standard $j$-dimensional normal density.
Here $v=o(1)$ on the contributing patches. For any bounded
measurable test $G_1$ of the Gaussian variables at the indicated
solution,
\begin{equation}\label{regress}
 \E_\perp\!\left[\frac{\vphi_{n-2}(z_*)}{|\det M|}G_1(W^*)\right]
 = f_Z(\res d/\gamma)\E[G_1(W)\mid Z=\res d/\gamma].
\end{equation}
This is ordinary linear regression, specified at every value
by the affine formula. The left side integrates over all
residual data, including independent extensions of the noise.

One must discard joint failures \emph{before} imposing a density
on the solved vector. The original cost is at most a polynomial
times $\mathfrak e_a$ since $J_r$ is bounded and the mark
ranges have polynomial volume. On good residual data a bounded
replacement can be restored on those failures with the
\emph{original} Gaussian weight, by \eqref{det} in reverse.
For bounded residual variables and solved coordinates both
weights are comparable. On the larger domains below they have
ratio $e^{o(H^2)}$ wherever \eqref{solved} holds and $J,|z|\le CH$.
To use this on the failures themselves, the coordinate part
of \eqref{center} holds for the replacement throughout the box. Integrate the derivative from the good reference as in
Lemma~\ref{coords}. At fixed $v$ the derivative of $\res d$
in $\gamma z$ differs from $M$ by $O(|v|+a^c)$, and
$\res W_v$ has the same bound on its coefficient difference
from $M$ by smoothness of the controls on these patches.
Thus \eqref{solved} holds there with possibly smaller $c$.
Residual failures cost $\mathfrak e_a$ directly in the new
variables for bounded weights. These observations permit
\eqref{regress} after restoration. No exceptional event is
conditioned at an individual null value of $Z$.

\section{Approach from the Interior}\label{inside}
Take $a=\gamma^{1-\epsilon}$ with $\epsilon>0$ small enough
that $a^{1+c}/\gamma\to0$ for all preceding positive gains,
and $a^3/\kap\to0$. There is no condition on the ratio $t/a$.
We derive an integrable bound after averaging over the residual
variables in \eqref{measure}. Put $w=\res d/\gamma$,
$y=(r-\geom(d))/\gamma$. For bounded $(w,y)$, $d\to0$,
the averaged factor $\vphi_{n-2}(z)J_r/|\det M|$ can be
replaced by
\begin{equation}\label{interiorkernel}
 G_0(w,y)= f_Z(w)\E[\phi_{S_L}(y-T(W))\mid Z=w]
\end{equation}
with error tending uniformly to zero, in the restored integrals
of Section~\ref{book}. It is a nonsingular Gaussian density in
$(w,y)$, since $S_L>0$. In particular $\int G_0(w,y)\dd y=f_Z(w)$.
To check the replacement, first bound $J$ by a fixed constant.
Then \eqref{solved} implies bounded $z$ and $z-z_*=o(1)$.
Use \eqref{center}, \eqref{varrate}, \eqref{densitycompare}
and \eqref{regress}. Remove the fixed bound by its tail.

For all $w,y$ on the good set the averaged integrand before
restoration is at most
\begin{equation}\label{interiorenv}
 C_N(1+|w|+|y|)^{-N}
\end{equation}
for every $N$, up to errors with negligible integrated mass.
Indeed $|w|\le C(1+J+|z|)$ and
$|y|\le C(1+J+|z|)+|r-f_\eta|/\gamma$.
Use the standard normal density of $z$, the Gaussian tail of
$J$ and the last envelope of Lemma~\ref{sphere} separately.
When $|w|>C_2 H$ the good-set restriction either fails or has
exponentially small mass by the same estimates, increasing
$C_2$ first. Equivalently one can discard this part before
solving, using the original Gaussian tail and \eqref{center}.
For this argument choose the original cutoffs on $J,|z|$
before $C_2$ and then enlarge the coordinate box for coverage.
The sign ambiguity strips have integrated cost
$O(\lambda_0\gamma^{1-n})$ in a fixed patch by the bounded
inverse Jacobian. Increase $K$ so this is smaller than the
polynomial lower bounds of Lemma~\ref{volume} and those at
the minimum. The same estimates permit a fixed slightly
enlarged patch at every transfer.

\subsection{The Maximum}
If $|w|+|y|\le M$, $M\ge1$, then
\[
 |\res d|\le M\gamma,\qquad
 |D(d)-t|\le M\gamma,\qquad P(d)\le C(t+M\gamma).
\]
For $M\gamma\le c't$ with $c'$ sufficiently small the radial
derivative obeys $E D\asymp t$ on this set. Indeed
$P\ge c t$ by Lemma~\ref{geom} and the upper bound
$|D|\le CP+C|\res d|$ there, and the errors in $ED$ are
absorbed by decreasing $c'$ and the patch. On a ray the residual
constraint gives an initial interval. Since the derivative is
positive throughout each level in the target band on that
interval, each such level is crossed at most once. Hence this
set has volume at most
\[
 C(M\gamma/t)V(Ct,M\gamma).
\]
For detail, along each contributing ray all radii lie in a
relative interval of width $CM\gamma/t$, by integration of
$\dd\log r'=\dd D/(ED)$. The radii up to its upper end
contribute to the volume on the right by monotonicity of $P$
and $|\res d|$. When $M\gamma>c't$ use the whole volume bound
$V(C(t+M\gamma),M\gamma)$ instead. Both estimates are bounded
by $C(1+M)^C(\gamma/t)V(t,\gamma)$ by dilation. Dyadic summation
of \eqref{interiorenv} now permits arbitrary large fixed
truncations with vanishing relative cost.

On bounded scaled gaps and residuals integrate in polar
coordinates using $D=t+\gamma y$. A ray with $|\res(b_\omega
\omega)|\le M\gamma$ crosses every such level at
$r'=b_\omega(1+o(1))$, uniformly. In fact at
$(1\pm\epsilon')b_\omega$ the loss $P$ brackets $t$ by
fixed multiples of $\epsilon't$ and $D=P+o(t)$ there.
The converse follows in the same way at a crossing.
Moreover $ED(r'\omega)=EP(b_\omega\omega)+o(t)$.
Thus $w$ changes by $o(1)$ and the Jacobian is
\[
       \frac{\gamma b_\omega^n}{EP(b_\omega\omega)}(1+o(1)).
\]
Use smooth compact truncations in $w,y$ to avoid boundary
issues. Their integrated replacement errors are $o(\gamma
V(t,\gamma)/t)$ by the volume bounds. Now integrate
\eqref{interiorkernel} in $y$ and remove the truncations.
Equations \eqref{measure} and \eqref{radial} prove
\eqref{intformula}, with relative error by Lemma~\ref{volume}.

\subsection{The Minimum}
Here $n=2$. The geometry is smooth and $d$ translates to the
usual line parameters with Jacobian
$|u_2-u_1|^{-1}(1+o(1))$. At a stationary minimum
$\geom(d)-l=Q(d)+O(|d|^3)$ where $Q$ is the positive
quadratic form $\tfrac12 D^2 F$ in linearized coordinates.
The same expansion holds after radial differentiation with
leading term $2Q$. The cone is exact in heights. The area of
the unit sublevel of $Q$ in this cone, times the parameter
Jacobian and $c_0'$, is $p_LJ_L$ by the ellipse substitution.
At an edge minimum take inward height $y_1=\pm d_1>0$
and slope $b'=(d_2-d_1)/(u_2-u_1)$. Then
\[
 \geom-l=g_L y_1+h_L(b')^2/2+
             O(y_1^2+y_1|b'|+|b'|^3).
\]
The change from perpendicular to vertical height costs
$O(y_1(b')^2)$. Under $(y_1,b')\mapsto
(\lambda' y_1,\sqrt{\lambda'} b')$ the leading term has
degree one, and the error retains its bound upon differentiation
in $\log\lambda'$. The sublevel area of the leading form at $t$
in these parameters is $4\sqrt{2/h_L}\,t^{3/2}/(3g_L)$.

For both forms use the above dilations (ordinary square-root
dilation in the stationary case). The sublevel volumes are
$C t^j$ with $j=1$ or $3/2$. The shell of width $M\gamma$
costs $O(M\gamma t^{j-1})$ when $M\gamma\le t/2$ by the radial
derivative bound, and $O((t+M\gamma)^j)$ otherwise. Thus
\eqref{interiorenv} again justifies truncation. Substitution
in the radial variable and $\int G_0(0,y)\dd y=1$ give
the derivatives of those sublevel volumes times the indicated
parameter factors. This finishes Theorem~\ref{intth}.

\subsection{Reading the Order from the Geometry}
At a maximum reorder the poles by increasing
$h_i=t^{p_i^*}$, so the strongest comes first. The proof
above allows any primary pair of poles and any order of the
rest. Give every uncharged anchor width $h_i=\infty$, except
that $h_2=t$ when $m=1$. Put
\[
 h_2'=\begin{cases}
 \min(h_2,\max(h_1,\gamma))&
 \text{both anchors incident and }u_1\text{ strictly outside }
                         [u_A,u_B]_{\rm hull},\\
 h_2&\text{otherwise}.
 \end{cases}
\]
The interval here is the convex hull irrespective of order.

\begin{cor}[Mixed Orders]\label{mixed}
For every interior approach to $l_+$ with $t/\gamma\to\infty$,
\begin{equation}\label{readorder}
 D_L(l_+-t)\asymp
       \frac{h_1 h_2'}{t}\prod_{i=3}^n \min(1,h_i/\gamma).
\end{equation}
Whenever the ratios $h_i/\gamma$ have limits in $[0,\infty]$,
the quotient by the right side has a finite positive limit
given by the integral below. In particular, for
$t=c'\gamma^\theta$ with $c'>0$ and $0<\theta<1$, the smallest
power of $\gamma$ among competing maxima wins, with ties
decided by constants.
\end{cor}
\begin{proof}
We compute $V(t,\gamma)$. All constants may depend on the
configuration. If $h_2\le\gamma$, the constraints imply
$|d_i|\le C\min(h_i,\gamma)$ at every point. Conversely
a small fixed multiple of this box with the side signs imposed
is feasible. Here $h_2'=h_2$. If $h_2\ge\gamma$, use
$d_1,d_2,(\res d)_i$ as coordinates of unit Jacobian.
The upper bounds are $Ch_1,Ch_2,\gamma$. When $m=1,n=3$
use \eqref{opposite} for the second bound. In the exceptional
geometry the coefficients $(u_A-u_1)/(u_2-u_1)$ and
$(u_B-u_1)/(u_2-u_1)$ have equal strict sign, so the two
inequalities imply $|d_2|\le C(h_1+\gamma)$. This gives the
claimed smaller box.

For its lower bound take all constants in the following
constructions sufficiently small. In the ordinary geometry
with $h_1$ comparable to $h_2$, take a strictly feasible
affine line at scale $h_2$ and allow small perturbations in
the indicated widths. If $h_1$ is much smaller, use a slope
giving the correct signs away from $u_1$ at scale $h_2$,
then give $d_1$ the required sign if any. Such a slope exists
when the anchors straddle $u_1$, one is at $u_1$, or there
is at most one incident anchor. In the exceptional geometry
with $h_1\ge\gamma$ one can again take a strictly feasible
affine line, this time at scale $h_1=h_2'$. If $h_1<\gamma$
then $h_2'=\gamma$. Use independent signed heights of widths
a small multiple of $h_1$ at the first point and $\gamma$
at the others, giving residuals at most $\gamma$. These
boxes have the asserted volume. Apply Lemma~\ref{volume}.

Here is a direct rule for the constant. In the first case
use $d_i=\min(h_i,\gamma)y_i$. In the second set
$d_1=h_1y_1,d_2=h_2'y_2,(\res d)_i=\gamma y_i$ for $i>2$.
Write $d=Ty$, $Q(y)=P(Ty)/t$, $f(y)=f_Z(\res Ty/\gamma)$.
After removal of \eqref{readorder} the constant is the limit
of $c_0'/|u_2-u_1|$ times
\begin{equation}\label{flux}
 \int_{\{Ty\in\mathcal O,\ Q(y)\le1\}}
     \operatorname{div}_y\left(y\, f(y)
                    \frac{\chi_0(Q(y))}{E Q(y)}\right)\dd y ,
\end{equation}
where $\chi_0$ is smooth, zero up to $1/2$ and one near one.
Indeed $|\det T|/(t\gamma^{n-2})$ is the displayed order.
Integrate the radial derivative on each ray to obtain
\eqref{radial} at level one. Only radial derivatives occur
in the divergence. Consider first a sequence staying in either
one of the two cases. The rows inside $Q$ (before taking
powers) and $\res T/\gamma$ converge. In the first case their
coefficients use only $\min(1,h_i/\gamma)$ and
$\min(1,\gamma/h_i)$. In the second the extra ratios for
poles $i>2$ are $h_1/h_i,h_2'/h_i$ and $\gamma/h_i$.
These have limits by the fixed powers of $t$ and the formula
for $h_2'$. Normalize each sign row of $T$ by its norm.
For nonprimary rows in the second case divide first by $h_2'$.
The coefficient of $y_2$ is fixed and nonzero, and the two
ratios $h_1/h_2',\gamma/h_2'$ have limits. All normalized
sign rows therefore converge. If $h_2/\gamma\to1$ across the
two cases, then $h_2'/\gamma\to1$. The limiting coordinates
for $i>2$ differ by subtraction of the affine interpolant
divided by $\gamma$, a triangular shear of determinant one.
This linear substitution preserves radial differentiation and
gives the same limiting integral in both cases.
The limiting $Q$ has a nonzero first term and is
strictly increasing on almost every ray. Hence the sign and
level boundaries are null. On $|\res Ty|\le M\gamma$ the
box proof puts all contributing $y$ in a fixed ball depending
on $M$, since the exceptional second bound becomes
$C(h_1+M\gamma)$. The integrands there are uniformly bounded
by radial differentiation. The tail is uniformly negligible
by Gaussian decay, the volume doubling estimate and
$E^2Q\le EQ$ on an orthant. Use a smooth truncation and then
let $M\to\infty$. This proves the stated limit and its
positivity by the two-sided order bound.
\end{proof}

\section{Approach from the Exterior}\label{outside}
\subsection{The Gaussian Integral}
At a minimum define $P_-$ to be the quadratic or edge form of
Section~\ref{inside}, and put $j=1$ or $3/2$ respectively.
Let $A_L$ be its unit sublevel volume in the cone times
$c_0'/|u_2-u_1|$ in height coordinates. With
$S^2=S_L^2+\var T(W)$ one has
\begin{equation}\label{lowconst}
 C_L(-x)=j A_L\int_0^\infty v^{j-1}\phi_S(x+v)\dd v
 \sim \frac{j A_L\Gamma(j) S^{2j}}{\sqrt{2\pi}S}
                     x^{-j} e^{-x^2/(2S^2)} .
\end{equation}
At a stationary line $\int k=\int uk=0$, so $\var T(W)=l^2 V_L$
by C, (12.6) and \eqref{process}. At the edge the pencil
derivative is zero, which removes the arbitrary second pin.
Thus \eqref{lowconst} agrees with C, (16.5)--(16.6).
The asymptotic follows by replacing $v$ by $v/x$ under the
integral. Here $e_L=j-1$.

At a maximum scale $d_i=\gamma^{p_i^*}y_i$ at poles and
$d_j=\gamma\varepsilon_j b_j$ at the remaining $k'=n-m$
anchors, where $b_j>0$, $\varepsilon_A=-1,\varepsilon_B=1$.
Let $d^b$ have zero pole coordinates and these signed anchor
coordinates without $\gamma$. In this subsection and the next, $B$ in a matrix product
denotes the following linear map, distinct from the anchor.
Define it and the last coordinate vector of $\R^{n-1}$ by
\[
 B b=(\res d^b,-\one_{\{m=1\}}g d_2^b),\qquad e=(0,\ldots,0,1).
\]
Use the full Gaussian density $G_0$ of \eqref{interiorkernel}.
With $p=\sum_{i\le m}p_i^*$, $k_c$ charged incident anchors, set
\[
 A_L=\frac{c_0'\,2^{m-k_c}}{|u_2-u_1|\,\Gamma(p)}
        \prod_{i=1}^m\frac{\Gamma(1+p_i^*)}{B_i^{p_i^*}} .
\]
Then the coefficient of C, (16.7), equals
\begin{equation}\label{upperconst}
 C_L(x)= A_L\int_0^\infty v^{p-1}\int_{b>0}
                    G_0((x+v)e+B b)\dd b\,\dd v .
\end{equation}
In fact solve the zero residual constraints at the poles by
Gaussian regression. At uncharged anchors integrate the
remaining residual coordinates over their allowed signs.
For one pole the primary anchor is a free height and the
other anchor, if present, has the residual shifted by
$\lambda d_2^b$. The last coordinate contains the smooth
linear term in \eqref{loss}. Now set $v_i=B_i|y_i|^{\beta_i}$
and integrate at $\sum v_i=v$ by the beta integral, including
both signs at an uncharged pole. This gives \eqref{upperconst}
and $e_L=1+\sum_{i\le m}(p_i^*-1)$.

For clarity, changing the primary pair among poles causes no
density correction. If $\widehat{\res}$ is a second residual
map including all contacts, then
$\widehat{\res}=D_0\res$ for an invertible matrix $D_0$ since
their kernels are both the affine functions. The two maps
from heights to (intercept, slope, residual) have absolute
Jacobians $1/|u_2-u_1|$ and $1/|\widehat u_2-\widehat u_1|$.
The transition is block triangular with identity in the
affine block. Hence
$|\det D_0|=|u_2-u_1|/|\widehat u_2-\widehat u_1|$.
Under the same white noise the new pinned process is the old
one minus its new affine interpolant. At zero pole residuals
that interpolant vanishes. Thus the density change cancels the
spacing change in both \eqref{intformula} and \eqref{upperconst}.

\subsection{Evaluation at Large Positive Argument}
For $m=1,n=3,g=0$, combine the two variables into
$b'=b_3+\lambda b_2$, using $\dd b_2\dd b_3$ pushed to
$b'\dd b'/\lambda$ by \eqref{opposite}. Absorb $1/\lambda$
into $A_L$. In the reduced integral denote the columns again
by $B$, and write the weight as $\prod b_i^{r_i-1}$ with
$r_i=1$ except for the combined variable, where $r_i=2$.
The columns are independent. Indeed for $m\ge2$ they are
distinct signed coordinate vectors, for $m=1,n=2$ use the
strict sign of $g$, and for $m=1,n=3$ the residual has
two nonzero coefficients of the same sign. In all cases
$|ue+B b|\ge c(u+|b|)$ for $u\ge0,b\ge0$ by compactness
and the absence of cancellation to zero.

Let $G_0(w)=c_G e^{-\|w\|_*^2/2}$ for the inverse covariance
metric. Minimize $\|e+B b\|_*^2/2$ over $b\ge0$. Let $h$ be
the unique minimizer, $w_*=e+B h$, and
\[
 I_L=\|w_*\|_*^2/2>0,\qquad
 \lambda_i'=\langle B_i',w_*\rangle_* ,
\]
where $B_i'$ denotes column $i$ of the reduced map. Partition the indices into
$P_+=\{h_i>0\}$, $P_0=\{h_i=0,\lambda_i'=0\}$ and
$P_s=\{\lambda_i'>0\}$. These exhaust the indices by one-sided
differentiation. Put $J'=P_+\cup P_0$,
\[
 \zeta=\sum_{P_+}(r_i-1)-\sum_{P_s}r_i,\qquad
 b_L^*=p-\zeta .
\]
With empty products or integrals equal to one, set
\begin{align}
 K_L={}&\frac{A_L c_G\Gamma(p)}{(2I_L)^p}
    \prod_{P_+}h_i^{r_i-1}
    \prod_{P_s}\frac{\Gamma(r_i)}{(\lambda_i')^{r_i}}\nonumber\\
 &\ \cdot\int_{\R^{P_+}\times\R_+^{P_0}}
      e^{-\|B_{J'}u\|_*^2/2}
                \prod_{P_0}u_i^{r_i-1}\dd u .\label{prefactor}
\end{align}
For a proof fix $X'=x+v$. Center $b$ at $X'h$ and use
displacements $u_i$ on $J'$ and $u_i/X'$ on $P_s$.
The linear exponent is $-\sum_{P_s}\lambda_i' u_i$ and
the quadratic remainder controls $|u_{J'}|^2$ uniformly by
column independence. This gives an integrable polynomial
times exponential majorant. The inner integral is therefore
asymptotic to its constant times $(X')^\zeta e^{-I_L(X')^2}$.
The error is uniform for $X'\ge x\to\infty$ by the definition
of a limit at infinity. Substitute $v=v'/x$ and dominate by
a polynomial times $e^{-2I_Lv'}$. This proves the second
equivalence in \eqref{outsharp}, including zero multipliers
at a boundary minimizer.

In particular, when all incident anchors are poles and $m\ge2$,
put $\Sigma^2=S_L^2+\var(T(W)\mid Z=0)$. There are no
columns. The answer simplifies to
\[
 I_L=\frac1{2\Sigma^2},\qquad b_L^*=p,\qquad
 K_L=\frac{A_L f_Z(0)\Gamma(p)\Sigma^{2p}}{\sqrt{2\pi}\Sigma}.
\]
Here conditioning on $Z=0$ is essential even for the rate,
since it can decrease the variance.

\subsection{Comparison on the Exponential Scale}
Use $a=\gamma^{1-2\eta_0}$ for $x\le\gamma^{-\eta_0}$ and
$a=t^{1-\eta_0}$ otherwise. Thus $t=o(a)$ and in both ranges
$H^2/(x^2+|\log\gamma|)\to\infty$. In the second range
$a/\gamma\ge \gamma^{-\eta_0}$, up to decreasing the exponent.
The parameter $\eta_0$ is chosen after all positive gains.
The constants in the preceding estimates are unchanged as
$\eta_0$ decreases, for sufficiently small $\gamma$ depending
on the chosen exponent.

Use \eqref{measure} and discard $|f_\eta-r|>Ca$ by
Lemma~\ref{sphere}. On the remaining set \eqref{center} gives
$|\res d|\le Ca$, $|\geom-l|\le Ca$. At a maximum
\eqref{coercive} gives $P_0\le Ca$ and $|d|\le Ca$.
For a wrong sign within $C\lambda_0$ the same conclusions
follow by moving those coordinates to zero and using the
H\"older bound for $P_0$. At a minimum $|d|\le C\sqrt a$
with inward height $O(a)$ in the edge case. This uses the
smooth expansions of Section~\ref{inside} with the same
allowance for sign errors. Thus $|v|=O(a^c)$ on both patches.

Use $P_-$ at a minimum and $P_{\rm out}$ at a maximum, denoting
the appropriate one by $P_s'$. At a maximum let $d^\circ$ be
$d$ with the poles set to zero, and at a minimum put
$d^\circ=0$. Equations \eqref{lossstep}, \eqref{center},
\eqref{solved} and \eqref{varrate} imply
\[
 \begin{split}
 |r-\geom(d)-s(t+P_s'(d))|+|\res(d-d^\circ)|&\le Ca^{1+c},\\
 |z-M^{-1}(\res d^\circ/\gamma-Z^\perp)|&\le CH a^c .
 \end{split}
\]
At the minimum the first estimate follows from the cubic
Taylor remainder or the edge expansion. At the maximum use
$|d_i|\le C a^{p_i^*}$ at each pole.
On $|z|+J\le C H$, the squared Gaussian arguments change by
at most $C H^2 a^c$ upon replacing the solved coordinates by
the displayed affine solution, the variance by $S_L^2$, and
the loop shift by $T(W)$ at the new coordinates. Consequently
\eqref{measure} after residual integration has the model integrand
\begin{equation}\label{modelout}
 \frac{c_0'}{|u_2-u_1|\gamma^{n-1}}\,
 G_0\left(\res d^\circ/\gamma,\,
                     s(t+P_s'(d))/\gamma\right)
\end{equation}
up to a relative factor $(1+o(1))\exp O(H^2a^c)$ and an
integrated additive error $\mathfrak e_a$. This uses
\eqref{regress} with the new affine solution and the restoration
argument of Section~\ref{book}. For a lower bound one applies
the comparison on the part with $P_-\le c'a$, or
$P_0+|d^\circ|\le c'a$, and $|z|+J\le C H$. The original
kernel approximation can be used there by increasing its gap
constant. For the omitted Gaussian tails the cost is
$\mathfrak e_a$ after integration, by the ordinary residual
Gaussian tails and $\vphi_{n-2}(z_*)$, first taking $c'$ small
relative to the coordinate box. For an upper bound enlarge
the patch constraints and use positivity. In each comparison
the sign cone is contracted or expanded by $C\lambda_0$ at
its faces. The cutoff $b_L$ is one away from fixed-tolerance
exceptions. The longitudinal weight can be squeezed between
$R^{-1}(\chi(q/R)\pm o(1))_+$ since on the good set $v=o(1)$
and the estimates and model are uniform in $q$.

On the exact cone the integral of \eqref{modelout} is
$\gamma^{e_L}C_L(sx)$, by \eqref{lowconst} or
\eqref{upperconst}. The omitted portion beyond the lower-bound
patch costs $\mathfrak e_a$ by the coercivity of the Gaussian
argument proved above and $t=o(a)$. To compare the expanded
and contracted cones, translate the active coordinates by
$\mp C\lambda_0$ in their respective signed directions. The
Jacobian is one. The unscaled arguments change by at most
$C\lambda_0^{\beta_0}$ in the patch, using $\beta_0=1$ at
a minimum. Since $K\beta_0> 4$, this is covered by the same
power error. For the lower bound translate a slightly smaller
patch into the allowed set. This procedure avoids an absolute
strip error when the answer can be exponentially small.

Finally $H^2 a^c=o(1)$ in the first range provided
$4\eta_0<c(1-2\eta_0)$. In the second it is $o(x^2)$ provided
$2\eta_0<c(1-\eta_0)$. Both are possible. The additive errors
are negligible relative to the model since its log is
$O(1+x^2+|\log\gamma|)$ in absolute value. This proves
\eqref{outsharp}--\eqref{outlog}.

\Needspace{8\baselineskip}
\section{A Relative Reduction Beyond the Power Window}\label{finite}
We give a separate answer when the log error above is too large
for ratios. Its price is increasing dimension. All inputs of
the integral below are deterministic classical data, ordinary
Gaussian coordinates and two angles. In particular there is no
expectation involving the unknown law of a conditioned loop,
its natural measure or a continuum Gaussian field in the formula.
The construction is for each fixed configuration. No assertion
of efficient numerical integration in high dimension is intended.

\subsection{An Effective Precision Convention}
We give a rule for the powers in the finite approximation.
For a scalar or bounded test error we write $\prec\gamma^j$
if it is $O(\gamma^j)$ outside an event of mass $O(e^{-c/\kap})$
under the law being discussed, allowing polynomial total
mass. Constants $c>0$ may depend on every fixed accuracy exponent.
A comparison using all requested powers is always made with
a \emph{finite} list chosen in the order below. An equivalent
unambiguous convention is to take a cutoff exponent $N$ larger
than a fixed configuration-dependent threshold and use successive
powers $N,N^2,\ldots$ for successive accuracy requirements.
We specify the order at the end. Angular and Gaussian integrals
below use probability measures.

\subsection{Cutoffs for the Candidates}
Use a bounded continuous function of the oriented side tests
and finitely many $Q_\eta$ integrals to select one candidate.
More explicitly choose smooth compactly supported plane tests
whose round line integrals distinguish the finite set of
\emph{unoriented} extremizers. Bumps around points of one line
off all the others suffice. Use a continuous Lipschitz cutoff
of these integrals equal to one in a small neighborhood of the
chosen vector and zero near the others. For the orientation test
use a fixed witness point off every extremizer, on the left of
the desired oriented line. Include its left-side test along with
the given $A,B$ tests. By Lemma~\ref{expfix} the cost of the
change of cutoff is $O(e^{-c/\kap})$ in density at the target.
To justify this and later replacements, define
\[
 d\mathfrak m_\gamma=
 \nroot_\kap(\dd\eta)\,\PP_X(\dd X)
 \frac{\lik_\gamma}{\E\lik_\gamma}
       \frac{q_\gamma(\gamma^{-1}\log(r/R^\circ_\gamma))}
            {\gamma r}.
\]
On a fixed compact hitting restriction it assigns
$O(e^{-c/\kap})$ to any fixed distance from the graph of
\emph{all} oriented lines of length $l$, by the proof of
Lemma~\ref{expfix}. If $A,B$ pass the side tests, or are
limits of such tests with vanishing perturbations, every graph
limit is a weak separator. Only the finitely many extremizers
remain. In particular the witness sign is stable there.
Write $M_L$ for the mass with the new cutoff and exact side
tests. Then
\begin{equation}\label{ML}
 M_L\sim \frac{|A-B|}{2\pi} D_L(r),\qquad
                          \log M_L=o(1/\kap)
\end{equation}
by C, Proposition 7 and the results already proved.
No relative estimate from this section is used in \eqref{ML}.

\subsection{An Anchor Stability Bound}
Uniform absolute tube estimates of polynomial size would be
insufficient here. We need the following relative assertion.
\begin{lemma}[Side Stability]\label{sides}
For any $\epsilon=\gamma^j$ with $j$ sufficiently large, the
$\mathfrak m_\gamma$ mass in the candidate patch with $A,B$
passing their side tests up to distance $\epsilon$, and at least
one of them within $\epsilon$ of the curve, is $o(M_L)$.
Here passing up to distance $\epsilon$ allows a wrong side only
within that distance. We work on a fixed compact hitting
restriction enlarged to contain the anchor segment and the
patch. The statement also holds if the patch cutoff is enlarged
slightly. The witness stays on its required side.
\end{lemma}
\begin{proof}
First note the following continuity with exponential accuracy.
For any prescribed $j_0$, sufficiently small direct similarities
$T$ with coefficients within $h'=\gamma^{j_1}$ of the identity
satisfy, for each deterministic $T$,
\begin{equation}\label{close}
 |R^\circ_\gamma(T\eta)-R^\circ_\gamma(\eta)|\prec\gamma^{j_0}
\end{equation}
uniformly in $T$ on a fixed compact hitting restriction. Indeed
C, (4.3), transports $Q$ with the spherical Jacobian to power
$d_\kap$. On the ball bound the two weighted base measures
have a common positive power bound and bounded Lipschitz
distance $O((h')^\xi)$ for some $\xi>0$, by removing balls
of radius $(h')^{\xi_1}$ about the marks and then using
the smooth derivative estimates, with $\xi_1$ small.
For these two measures the $L^2$ difference of Wick masses
at any sufficiently small fixed coupling is $O((h')^{\xi_2})$
for some $\xi_2>0$. Indeed the mixed two-point integral uses
$e^{cG}$, whose near-diagonal part is $O(r'^\xi)$ by the power
bound for small $c$, and whose remaining Lipschitz norm is
$O(r'^{-C})$. Optimize with $r'$ a small power of $h'$.
Nelson's inequality at $p=c'/\kap$ upgrades this to $L^p$
for the actual coupling. Take $j_1$ sufficiently large and
use Markov. The denominator $Z_0$ is in $[1/2,2]$ outside
exponential exceptions by Lemma~\ref{expfix}'s chaos argument.
This proves \eqref{close}. In the candidate patch we can also
restrict $R^\circ_\gamma$ to $[l/2,2l]$ up to exponentially
small mass by \eqref{exactq}. On a slightly larger compact
positive interval the log derivative of the kernel in
$R^\circ_\gamma$ is $O(\gamma^{-2})$. Thus $j_0=4$ suffices
for a multiplier $1+o(1)$. All failures transfer under the
fixed $L^2$ bound on $\lik_\gamma$. Uniform bounds for each
deterministic $T$ suffice by integration.

Vary $T^{-1}A,T^{-1}B$ independently and uniformly in disks
of radius $h'/C$ at the original points. They determine a
direct similarity since $A\ne B$. Rooted mass changes by a
constant $1+O(h')$ by similarity covariance. The cutoff can
be enlarged by a fixed amount and later shrunk at exponential
cost, by the preceding localization. Take $\epsilon\ll h'$.
Except at exponential cost, whenever an anchor passes up to
$\epsilon$, a fixed positive fraction of its disk passes
exactly. If its distance is at least a quarter disk radius
use the central subdisk. Otherwise use a local line and its
correct sides at that scale by Lemma~\ref{expfix} with small
fixed tolerance. Independence gives the product lower bound.
Consequently the mass with both tests relaxed by
$h''=\gamma^{j_2}\ll h'$ is $O(M_L)$, by averaging the exact
tests and changing variables with \eqref{close}.

Now repeat the average at radius $h''/4$. To bound the mass
with one anchor $\epsilon$-close, change variables for each
similarity first. The resulting loop passes both tests up to
$h''$ and the image of the specified anchor must be within
$2\epsilon$ of it. Under this average the image has plane density
at most $C/(h'')^2$ in its disk. Conditional on the other
perturbation the map from the chosen perturbation has derivative
$-I+O(h'')$ on a convex disk. Except for exponential mass, in
the enlarged disk the trace is contained in a tube of width
$\tau h''$ around a line for any fixed $\tau>0$, by the same
rescaled comparison. The area fraction is at most
$C(\tau+\epsilon/h'')$. Thus the desired mass divided by $M_L$
has limsup at most $C\tau$. Take $\tau\downarrow0$. This
argument uses two distinct averaging radii and no product
assumption on the sides of the original curve.
\end{proof}

\subsection{The Finite Integral}
The construction uses the positive Green density. All Gaussian
integrations are ordinary standard normal integrations.

\lead{Sphere coordinates.}
For $r'=(1+x'\cdot y')/2$ on the unit sphere use
\[
 G_N(x',y')=\frac12\sum_{j=1}^N
          \frac{(r')^j-1/(j+1)}{j}.
\]
Each summand is positive semidefinite. Take the $j$th tensor
power of $(1,x')/\sqrt2$ and subtract the sphere mean of that
feature, since the mean pair product is $1/(j+1)$ independently
of the fixed point. Use symmetric tensors of rank at most
$\binom{j+3}3$ in degree $j$. Let $X_N$ have covariance $G_N$
with independent degrees. Use $X_N$ in $Z_0,U,\lik_\gamma,
R^\circ_\gamma$, Wick ordering with its own variance. Write
$Z_N$ for the resulting area factor. Use the weight
\begin{equation}\label{cap}
 \lik^{(N)}=\one_{\{1/2\le Z_N\le2\}}
  \min\big(\lik_\gamma(X_N),\exp\{(t+\gamma^{1/2})/\kap\}\big).
\end{equation}
For the length numerator multiply the base $h$ by smooth
cutoffs removing round balls of radius $\epsilon_1$ at every
mark and at infinity, with transition at twice that radius.

\lead{Two angles and a disk.}
Use the tip and gap angles $(\theta,\vartheta)$ of C, (2.3),
with density $\dd\theta/(2\pi)\,\sin(\vartheta/2)\dd\vartheta/4$,
omitting gaps outside $[\pi/3,5\pi/3]$ without renormalizing.
At capacity cutoff $a_0$ use the disk $|z|<1/a_0$ with chord
from $-e^{-i\theta}/a_0$ to $-e^{-i(\theta-\vartheta)}/a_0$.
Let $\psi$ be the M\"obius map from $\HH$ onto the disk taking
$0,\infty$ to these endpoints in order with $\Im\psi^{-1}(0)=1$.
Explicitly, for $w_0=-\cot(\vartheta/2)+i$,
\[
 \psi(w)=-\frac{e^{-i(\theta-\vartheta)}}{a_0}
                    \frac{w-w_0}{w-\overline w_0}.
\]
In particular $|(\psi^{-1})'(0)|=2a_0$.
For each test $U'$ of $Q$ in the candidate cutoff and the
cut-off length numerator, set
\begin{equation}\label{pullfinite}
 f_{U'}(w)=e^{\kap(\log2-1/2)/8}\,U'(\psi(w))
                   g(\psi(w))^{d_\kap/2}|\psi'(w)|^{d_\kap}.
\end{equation}
For the length numerator $U'$ includes the Wick factor of
$\gamma X_N/2$, independent of the two angles. The support
is in a fixed compact of $\HH$ for small $a_0/\epsilon_1$.

\lead{Gaussian increments and a stopped density.}
Take a real piecewise linear path $B^\Delta$ on $[0,T_0]$
with independent normal increments of variance the interval
length, starting at zero, on a uniform mesh with
$\lceil T_0/\Delta\rceil$ intervals. Solve the half-plane
equation $\partial_s g_s=2/(g_s-\gamma B^\Delta_s)$ from
each required point and differentiate in its starting point.
Put $Z_s(w)=g_s(w)-\gamma B^\Delta_s$ and stop at $\tau(w)$,
the earlier of $T_0$ and the first time $\Im Z_s(w)=h_0$.
Use the positive integral
\begin{equation}\label{stopped}
 \widehat Q(U')=\int_\HH f_{U'}(w)
       |g_{\tau(w)}'(w)|^{2-d_\kap}G_\kap(Z_{\tau(w)}(w))\dd^2 w ,
\end{equation}
where, for $w=x'+iy'$,
\[
 G_\kap(w)=
 \frac{(4-\kap)(1-\kap/8)2^{d_\kap-2}}
      {2\int_0^\pi\sin(v)^{8/\kap}\dd v}
 (y')^{d_\kap-2}(1+(x'/y')^2)^{-(8/\kap-1)/2}.
\]
All required starting heights exceed $2h_0$.
For each side test start from $\psi^{-1}(P)$ and observe
$\Re Z_s/\Im Z_s$. At the first exit of $(-4,4)$ assign
left at the negative end and right at the positive end.
If the ratio starts outside use its sign immediately. If there
is no exit by $\tau(w)$, set the test product to zero.

\lead{Combination.}
Let $\widehat b_L$ denote the product of the three side tests
and the chosen Lipschitz cutoff on the values \eqref{stopped}.
Form $\widehat R$ from the length numerator \eqref{stopped}
and $Z_N$, with the scalar of Section~\ref{kernel}. Set
\begin{equation}\label{positive}
 \boxed{\displaystyle
 \mathcal J_{\gamma,L}(r)=
 \frac{\pi a_0^{-\alpha_\kap}}{|A-B|\,\gamma r}
 \frac{\displaystyle\int\widehat b_L \lik^{(N)}
          q_\gamma(\gamma^{-1}\log(r/\widehat R))}
      {\displaystyle\int \lik^{(N)}} .}
\end{equation}
The numerator integrates the angles, field coordinates and
Gaussian increments, the denominator the field only. Use zero
on an omitted gap or vanishing test. The factor $\pi/|A-B|$
is the ratio of C, (2.5), to the limiting oriented separating
mass. We verify the approximations and specify their sizes next.

\subsection{Verification of the Finite Integral}
\lead{Field and excision.}
Realize $X$ as the sum of the Gaussian degrees of $G_N$
up to infinity, testing against smooth functions. Indeed
the covariance series has limiting kernel
$-\frac12\log(1-r')-\frac12=G$ off the diagonal, with
an integrable log majorant. On a common positive power bound
for a finite measure, the $L^2$ difference of its two Wick
integrals at a sufficiently small fixed coupling is $O(N^{-c})$.
The mixed covariance is $G_N$. Within distance $N^{-1/4}$
use the integrated singular majorant for both kernels. Outside,
the omitted series is $O(N^{-1}+e^{-c\sqrt N})$, including
the subtracted constants. The same argument applies to $U$.
At actual coupling use Nelson with $p=c'/\kap$ and Markov as
in \eqref{close}. The excised base mass is
$O(\epsilon_1^{\bbeta-\max a_i})$ on the round ball bound.
Its Wick integral has $L^2$ norm at a small fixed coupling
bounded by a positive power of $\epsilon_1$ by the same
two-point estimate. Thus the errors in $Z_0,U,R^\circ_\gamma$
can be made $\prec\gamma^5$ by increasing the powers,
using also a fixed bound on the original masses outside
exponential errors by the degree-zero estimate.

Restricting $Z_0,Z_N$ near one costs exponential mass.
The ratio of uncapped weights on the good set is $1+O(\gamma^3)$
by the explicit logarithm. There the true weight above half
the cap in \eqref{cap} costs at most $C$ times the reciprocal
cap by its bounded second moment. Even after polynomial
factors this is $o(M_L)$ by \eqref{outsharp}--\eqref{outlog},
since $t\gg t^2$ and $\gamma^{1/2}/\kap\gg|\log\gamma|$.
On bad sets the cap is $\exp(o(1/\kap))$, preserving exponential
accuracy. The integrated denominator converges to the same
positive constant. These estimates justify the use of the
normalized finite weight.

The Gaussian coefficients of $X_N$ are bounded by $\gamma^{-2}$
except on an exponential exception. Then the first derivative of
$\gamma X_N$ is polynomially bounded, since the tensor features
have norm at most one before centering and first derivatives
of norm $O(j)$. On a sufficiently fine polynomial mesh use
$\sup_x G_N(x,x)\le C\log(2N)$ and Gaussian tails to require
$|\gamma X_N|\le C'\log(1/\gamma)$, outside exponential mass.
Interpolate by the derivative bound. Thus each cut-off test
and its first derivative have polynomial bounds independent
of the subsequent smaller scales.

\lead{Eliminating the initial slit.}
Stop at $H_{a_0}$ in C, Section 2, so all separators occur in
the restriction for small $a_0$. By the conditional chord law
\cite[(4.3)]{zhan} and C, (2.2)--(2.3), the total mass is
$D_\kap a_0^{-\alpha_\kap}$ and the angles have the stated law.
The true remaining chart is $F_0\circ\psi$ where $F_0$ is
univalent on the large disk, $F_0(0)=0,F_0'(0)=1$, by inversion
as in C, Section 2. The initial portion misses $|z|<1/(4a_0)$.
For $|z|\le C/\epsilon_1$ distortion gives
\[
 |F_0(z)-z|\le C a_0 |z|^2,\qquad |F_0'(z)-1|\le C a_0 |z|.
\]
The inverse satisfies the same estimates there. For omitted gaps
the geodesic in the unit disk stays a fixed distance from zero.
The chord misses a sufficiently small fixed central disk
except with probability $O(e^{-c/\kap})$, uniformly in those
gaps. For gaps bounded away from zero use compactness of
the disk maps and the path bound of \cite[Theorem 1.2]{ap}.
For vanishing gaps use the maps in C, Proposition 7, converging
to a constant on a closed tube of the reference chord avoiding
the opposite boundary point. The inverse estimate for $F_0$
transfers the exclusion to every fixed physical compact.

For retained gaps $|\Re\psi^{-1}(0)|$ is bounded,
$|(\psi^{-1})'|\asymp a_0$ near the tested physical region,
and derivatives after scaling the disk to unit size are bounded.
By C, Lemma 13, the true integrals are those against the
chordal unit with $F_0\circ\psi$ in \eqref{pullfinite}.
Replacing this chart by $\psi$ costs $\prec\gamma^5$ by
taking $a_0$ sufficiently small after choosing the field and
excision. Indeed in physical coordinates the test change
and relative derivative and metric changes are at most $a_0$
times a polynomial independent of $a_0$ on the enlarged
support. The flat mass there is polynomially bounded by the
round ball bound and the metric factor. The transported
side-test points move by $O(a_0)$ on fixed compacts.
Side labels in the slit agree with those for the oriented
loop by orientation of the remaining chord. For this comparison
one can first work with the three points $F_0(P)$, $P=A,B$
and the witness, which have the same chord coordinates as
$P$ in the disk model. If the original and displaced signs
differ then the segment between them meets the trace. The
resulting error for $A,B$ is handled with the other side errors
below, without estimating that segment hit in absolute mass.

\lead{Approximating terminal content.}
For Brownian driving, the second proof of C, Lemma 10,
identifies \eqref{stopped} at $h_0,T_0$ as the integral
martingale with coefficient restricted to heights above
$h_0$ up to $T_0$. On fixed compact support in $\HH$,
Lemma~\ref{mom} and its proof bound the $L^p$ norm of the
square root of the omitted unscaled bracket by
\[
 C\|f_{U'}\|_{C^1}(h_0^{1/2}+T_0^{-1/2}),
                      \qquad p\le c/\kap .
\]
Its terminal error is thus $\prec\gamma^5$ on taking the
height small and horizon large, by the bracket argument
with fixed $a$. The tests are independent of the standard chord
given the angles and truncated field. Their norms cost only
polynomial factors in the already fixed scales.

The centered solutions before either height stop satisfy
\[
 |\Delta Z_s|\le \|\Delta W_{\rm drv}\|_\infty
   \exp\!\left(\int_0^s\frac{2\dd v}{|Z_v\widetilde Z_v|}\right)
 \le C h_0^{-1}\|\Delta W_{\rm drv}\|_\infty ,
\]
using both log heights. Here $W_{\rm drv}$ includes $\gamma$.
Logarithmic derivatives differ by at most $CT_0 h_0^{-3}$
times the solution error there. Both derivative moduli and
their reciprocals are at most $C/h_0$ by integrating the log
height. The driver supremum is polynomially bounded outside
exponential exceptions, hence so are $Z_s$ before stopping,
by the integral equation. In the terminal height strip
$|\partial_s\Im Z_s|=2\Im Z_s/|Z_s|^2$ has polynomially bounded
reciprocal. Thus the extra time to the second stop or truncation
is polynomial times the uniform driver error. Use also the
$1/3$-H\"older norm of the scaled Brownian driver on $[0,T_0]$,
at polynomial cost with exponential exceptions by rescaling
and the dyadic Gaussian estimate. Coupling by interpolation
bounds the uniform driver error by this norm times $2\Delta^{1/3}$.
The Green density and gradient at the retained heights are
bounded by fixed powers of $\gamma^{-1}$ and $h_0^{-1}$ directly
from the formula. Thus the additional error is bounded by a
positive power of the mesh times a polynomial in earlier
scales. Take $\Delta$ sufficiently small for $\prec\gamma^5$.
The deterministic estimates are simultaneous in the starting
point. This avoids a pointwise limit of stopped densities.

\lead{Deciding the sides.}
For the true driving motion, at the first hit of the ratio
$+3$ the probability of ending with the point on the left
is $O(e^{-c/\kap})$. Apply the domain Markov property,
scale the point to $3+i$ and use the fixed-tolerance path
bound of \cite[Theorem 1.2]{ap} about the imaginary axis.
The analogous assertion holds at $-3$ and for initial positions
already beyond either threshold in our fixed compact. Apply
these estimates to the two thresholds separately, including
a possible second sign. By the preceding flow comparison
until true height $h_0/2$, every reported sign is preceded by
the corresponding true threshold hit or that initial sign.
The true path cannot reach height $h_0/2$ while the polygonal
path is still above $h_0$, by the same estimate.

If neither exit is reported, the true ratio remains bounded
by five until height $2h_0$ or the time limit. The latter
cannot occur first for large $T_0$, since the square of
the height decreases at rate $4/(1+u^2)$ when the ratio is $u$.
During this evolution
\[
 \frac{\dd\log\crad_{\HH\setminus\xi[0,s]}(w)}
      {\dd\log\Im Z_s(w)}=\frac{2}{1+u^2}\ge\frac1{13}.
\]
Differentiate $\crad=2\Im Z_s/|g_s'|$ to see this.
The point is therefore within $C h_0^{1/13}$ of the chord,
since it started away from the real line. In physical coordinates
the distance is at most $C a_0^{-1}h_0^{1/13}+C a_0$.
Choose this smaller than the $\epsilon$ of Lemma~\ref{sides}.
If the products of side tests differ and one is nonzero,
the anchor tests pass up to this tolerance. Ambiguous
anchors have negligible relative mass by that lemma. The
witness ambiguity has exponentially small mass by localization.
The passage estimates use starting points fixed by the angles
alone and the comparison with true physical points is made
afterwards.

\lead{Order of the powers and conclusion.}
For a sufficiently large fixed integer $D'$ take
\[
 \begin{gathered}
 \epsilon=\epsilon_1=\gamma^{D'},\qquad N=\lceil\gamma^{-D'}\rceil,
 \qquad a_0=\gamma^{(D')^2},\\
 h_0=\gamma^{(D')^3},\quad T_0=\gamma^{-(D')^3},\qquad
                         \Delta=\gamma^{(D')^4}.
 \end{gathered}
\]
The powers of earlier inverse cutoffs incurred at each step
are bounded independently of $D'$. In the field supremum
estimate take the coefficient $C'$ proportional to $D'$
with a sufficiently large fixed factor, so the resulting
loss is a fixed power of $N$. Each positive power gain at
the next step beats the preceding costs. Choose the two averaging
exponents of Lemma~\ref{sides} before $D'$.
The error $\prec\gamma^5$ suffices for length and tilt by
the log derivative bounds. If $R^\circ_\gamma$ is outside a
slightly enlarged compact positive interval, both density
factors are exponentially small by \eqref{exactq} except on
the discarded errors. The Lipschitz cutoff remains one near
the selected vector and zero near other distinct vectors.
Outside a fixed compact hitting restriction the side tests
cannot both pass even with the small displacements, by
intersection with the perturbed anchor segment.
This localization may be done first, since the flow bounds
and threshold errors apply under the whole $H_{a_0}$ restriction
before imposing any ball bound. Its polynomial total mass
preserves exponential exceptions. On the resulting fixed
restriction the exact density bounds control all bad sets,
and the capped version costs at most a polynomial times
$\exp(o(1/\kap))$ there. Thus each comparison costs $o(M_L)$, giving
\eqref{positive} and \eqref{finiteresult} by \eqref{ML}.
The Gaussian dimension is $O(N^4+T_0/\Delta+1)$.
This completes Theorem~\ref{outth}.

\section{Transitions and Failure Tests}\label{tests}
\subsection{Four Poles on a Line}
Already for equal orders $a_i=1/2$ the number of poles affects
selection. For $m\ge2$ the rule \eqref{readorder} becomes
\[
 D_L(l_+-t)\asymp t^3\min(1,t^2/\gamma)^{m-2}.
\]
Both primary widths are $t^2$, even in the exceptional anchor
geometry. Each further pole costs one factor of
$\min(1,t^2/\gamma)$. If such candidates compete, the number
of contacts affects the power for $t\ll\sqrt\gamma$. For
$t\gg\sqrt\gamma$ they all have the same order.

Take $\chi=1$ at $-3,-1,1,3,\infty$ and $A=-1,B=1$
as in C, Section 21.5. The only maximum is the real line with
its two orientations. Here $P=\sum_{i=1}^4 B_i\sqrt{|d_i|}$.
Put $h'=t^2/\gamma$. Formula \eqref{intformula} gives
\[
 D_L(l_+-t)\sim\frac{c_0't^7}{|u_2-u_1|\gamma^2}\,J_4(h'),
 \quad J_4(h')=\int_{\mathcal O\cap\{P=1\}}
 f_Z(h'\res y)\frac{\dd\cH^3(y)}{|\nabla P(y)|}.
\]
As $h'\downarrow0$, dominated convergence and the simplex
calculation give
\[
 J_4(0)=\frac{4\cdot 2^4 f_Z(0)}
                {\Gamma(8)\prod B_i^2}.
\]
As $h'\to\infty$, use coordinates $y_1,y_2,\res y$ of unit
Jacobian. For $z$ fixed let $V_z$ be the area in the first
two coordinates with $\res y=z$, $y\in\mathcal O$, $P(y)\le1$.
It is bounded, compactly supported and continuous at zero.
Indeed the affine slice has only finitely many excluded
lines of signs and coordinate zeros, and its level one has
zero area by homogeneity. Its interior has positive area by
strict feasibility. Homogeneity on all four coordinates gives
\[
 J_4(h')=8\int f_Z(h'z)V_z\dd z+
              2\int (h'z)\cdot\nabla f_Z(h'z)\,V_z\dd z .
\]
Differentiate the weighted sublevel volume at level one to see
this identity. Thus $(h')^2J_4(h')\to(8-4)V_0=4V_0$
by Gaussian integration by parts. The density crosses over
to order $t^3$. Extending the small-$h'$ constant to the
entire interior would give an unbounded ratio.
Both orientations have equal weights by reflection and reversal.
For the actual rooted law reflection about the real line
exchanges the sides and reversal exchanges them back, preserving
the length law and interchanging the two oriented candidates
by \cite[Theorem 4.1]{zhan} and round field symmetry. This
also decides their exterior tie, even beyond the power window.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=8.45cm,y=.68cm,font=\small]
 \draw[steel!23] (0,3)--(1,3) (0,4)--(1,4) (0,5)--(1,5);
 \draw[steel!70,dashed] (.5,0)--(.5,5.2);
 \draw[steel,-{Stealth[length=4pt]}] (0,0)--(1.11,0) node[right]{$\theta$};
 \draw[steel,-{Stealth[length=4pt]}] (0,0)--(0,5.85)
         node[above]{$E_m(\theta)$};
 \foreach \x/\labelx in {0/0,.5/{\frac12},1/1}
   \draw[steel] (\x,0)--(\x,-.12) node[below,ink]{$\labelx$};
 \foreach \y in {3,4,5}
   \draw[steel] (0,\y)--(-.01,\y) node[left,ink]{$\y$};
 \draw[ink,very thick] (0,0)--(.5,1.5);
 \draw[steel,very thick,dashed] (.5,1.5)--(1,3) node[right]{$m=2$};
 \draw[sea,very thick,dash dot] (.5,1.5)--(1,4) node[right]{$m=3$};
 \draw[brick,very thick] (.5,1.5)--(1,5) node[right]{$m=4$};
 \fill[ink] (.5,1.5) circle (2.1pt);
 \node[ink,anchor=west,fill=white,inner sep=2pt] at (.065,4)
             {$t\gg\sqrt\gamma$};
 \node[ink,anchor=west,fill=white,inner sep=2pt] at (.595,1.1)
             {$t\ll\sqrt\gamma$};
\end{tikzpicture}
\caption{Density exponents for $t=\gamma^\theta$ and pole
orders $1/2$. The exponent
$E_m(\theta)=3\theta+(m-2)(2\theta-1)_+$ determines the order
$\gamma^{E_m(\theta)}$ for $0<\theta<1$. At $\theta=1/2$
the four-pole constant depends on the residual Gaussian law.}
\label{powers}
\end{figure}

\Needspace{12\baselineskip}
\subsection{An Exact Tail Test}
Even with the centered factor fixed, the density of the
Gamma log coordinate in \eqref{exactq} satisfies, as
$|v|\to\infty$ and $\gamma|v|\to0$,
\[
 \log\frac{q_\gamma(v)}{\phi_{1/(2\sqrt\delta)}(v)}
 =-\frac43\delta\gamma v^3-2\gamma v+
                              O(\kap+\kap v^4).
\]
At $v=\pm\gamma^{-1/3}$ the ratio has the two different
limits $e^{\mp4\delta/3}$. This disproves an unrestricted
relative Gaussian comparison for this factor alone. It
does not prove the failure of any particular cancellation
in the full loop mixture. The finite formula keeps
\eqref{exactq} intact.

\subsection{Scope}
The estimates hold for fixed distinct marks and fixed charges.
No positive lower bound uniform in coalescing marks or
orders approaching the integrability threshold is claimed.
The finite formula is a relative asymptotic reduction with
growing dimension. At a deep exterior tie a fixed-dimensional
description would require finer control of the nonlinear
costs than \eqref{outlog}. The powers used in the proof are
existence bounds. We make no claim of optimality of the
window in \eqref{outsharp} or of applicability to a fixed
target separated from the classical interval.

\Needspace{17\baselineskip}
\begingroup
\raggedright

\endgroup
\end{document}